\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=2.3cm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Graph systems over Z\_d: rigidity, gluing and exact tracial values},
  pdfauthor={Igor Postanovsky}}
\newcommand{\DataDOI}{\href{https://doi.org/10.5281/zenodo.25580624}{doi:10.5281/zenodo.25580624}}
\newcommand{\PubDate}{24 December 2026}

\numberwithin{equation}{section}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate,1]{label=\textup{(\alph*)}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\nutr}{\nu_{\mathrm{tr}}}
\newcommand{\om}{\omega}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Prb}{Pr}
\title[Graph systems over $\mathbb{Z}_d$]{Graph systems over $\mathbb{Z}_d$:\\ rigidity, gluing and exact tracial values}
\author{Igor Postanovsky}
\address{Independent researcher, Germany}
\thanks{ORCID: \href{https://orcid.org/0009-0000-5338-7809}{0009-0000-5338-7809}.
This work is licensed under the Creative Commons Attribution 4.0 International License (CC BY 4.0),
\url{https://creativecommons.org/licenses/by/4.0/}.}
\date{Version 1, \PubDate}
\begin{document}

\begin{abstract}
A graph system over $\Z_d$ has one variable for every edge of a graph and one linear equation for every vertex. We replace the variables by unitaries of order $d$ that
commute whenever they occur in a common equation, and ask how many equations can hold on average in a tracial state.
We introduce a rigidity property that is preserved by minors and by gluing at a vertex or along an edge. So for odd $d$
no connected graph without a $K_{3,3}$ minor has a perfect operator solution if its right-hand sides do not add up to $0$. We prove a formula for the value of two graphs that share one vertex.
For infinitely many nonplanar graphs with blocks $K_{3,3}$ and $K_5$ operators are not better than scalars if $3$ divides $d$ but not the sum of the right-hand sides.
For every prime $p$ and $n\ge2p-1$ the system of $K_{3,n}$ over $\Z_p$ has perfect operator solutions for all right-hand sides.
For $K_{3,5}$ the central element $J$ of the solution group has order $3$ for $d=3$, but order $1$ for every prime $d\ge5$; this answers a question of Slofstra and Zhang affirmatively.
The values rest on computer-checked sum-of-squares certificates.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Attach a unitary matrix of order $d$ to every edge of a graph, such that matrices on edges with a common vertex commute. Prescribe for every vertex the product of the matrices around it, as a $d$-th root of unity. If numbers cannot satisfy all these
conditions, can matrices do better?

For $K_{3,3}$ and $d=2$ they can. The magic square of Mermin and Peres satisfies all six conditions, while numbers satisfy at most five. For $d=3$ the answer is the opposite: matrices, and more generally all operators with a trace, are no better than numbers.
For $d=3$ and the graph $K_{3,5}$ matrices win again, and all eight conditions can be satisfied; for $d=5$ this is impossible for $K_{3,5}$, but possible for $K_{3,9}$. Table~\ref{tab:values} shows some values. This paper studies how the answer depends on $d$ and on the graph, and what happens when graphs are glued together.

\begin{table}[ht]
\caption{The largest mean fraction of satisfied equations in a tracial state if the right-hand sides do not add up to $0$. Numbers reach exactly $1-\frac1m$, where $m$ is the number of vertices.}\label{tab:values}
\begin{tabular}{@{}lcccc@{}}
\toprule
graph&$m$&$d=2$&$d=3$&$d=5$\\
\midrule
connected planar&$m$&$1-\frac1m$&$1-\frac1m$&$1-\frac1m$\\[2pt]
$K_5$&$5$&$1$&$\frac45$&in $[\frac45,\frac{21}{25}]$\\[2pt]
$K_{3,3}$&$6$&$1$&$\frac56$&in $[\frac56,\frac{31}{36}]$\\[2pt]
two copies of $K_{3,3}$ with a common vertex&$11$&$1$&$\frac{10}{11}$&in $[\frac{10}{11},\frac{54}{55}]$\\[2pt]
$K_{3,5}$&$8$&$1$&$1$&in $[\frac78,1)$\\[2pt]
$K_{1,2,2,2}$&$7$&$1$&$1$&at least $\frac67$\\[2pt]
$K_{4,4}$&$8$&$1$&$1$&$1$\\
\bottomrule
\end{tabular}
\end{table}
The entries of the table follow from Proposition~\ref{prop:known} for $d=2$ and for $K_{4,4}$, from Proposition~\ref{prop:cover}(a) for planar graphs, from Theorems~\ref{thm:C}, \ref{thm:E}(c),(e) and Corollary~\ref{cor:alld}, and from Theorem~\ref{thm:quant} for the two copies of $K_{3,3}$ with $d=5$.

\subsection{The systems and their values}
Let $H$ be a finite connected graph with $m$ vertices. Parallel edges are allowed, loops are not, unless stated otherwise. Let $d\ge2$ and $\om=e^{2\pi i/d}$. Orient the edges, and put
$\varepsilon(v,e)=1$ if $e$ leaves $v$ and $\varepsilon(v,e)=-1$ if $e$ enters $v$. For $b\in\Z_d^{V(H)}$ the \emph{graph system} $(H,b)$ has a variable $x_e\in\Z_d$ for every
edge and an equation for every vertex:
\[ \sum_{e\ni v}\varepsilon(v,e)\,x_e=b_v\qquad(v\in V(H)). \]
Every edge occurs once with each sign, so a solution exists only if $s:=\sum_vb_v=0$. If $s\ne0$, then the best assignment satisfies all equations but one: a change of the variables along a path moves the defect
from one end to the other.

Now replace the variables by operators. Let $L_d(H)$ be the group generated by the $x_e$, $e\in E(H)$, with the relations $x_e^d=1$, and $x_ex_f=x_fx_e$ whenever $e$ and $f$ have a common vertex. Put
\begin{equation}\label{eq:Pv}
P_v=\prod_{e\ni v}x_e^{\varepsilon(v,e)},\qquad \cA(H)=C^*(L_d(H)),
\end{equation}
where $C^*$ is the full group $C^*$-algebra. For a tracial state $\tau$ on $\cA(H)$ the equation at $v$ is violated with probability $q_v=\Prb(P_v\ne\om^{b_v})$; here $\Prb(U=\lambda)$ is the trace of the spectral projection of a
unitary $U$ for the eigenvalue $\lambda$, taken in the von Neumann algebra of the GNS representation of $\tau$. The \emph{tracial value} is
\begin{equation}\label{eq:value}
\nutr(H,b)=\max_\tau\Bigl(1-\frac1m\sum_vq_v\Bigr)=1-\frac{Q_H(s)}m,\qquad Q_H(s)=\min_\tau\sum_vq_v .
\end{equation}
The extrema exist because the tracial states form a compact convex set, and $Q_H$ depends only on $s$, see Section~\ref{sec:basic}. The best assignment gives $Q_H(s)\le1$, that is, $\nutr(H,b)\ge1-\frac1m$.
We write $Q_{H,d}$ if $d$ has to be specified.

Perfect solutions, $Q_H(s)=0$, are described by a group. Let $\Gamma_d(H,b)$ be generated by the $x_e$ and a central element $J$ with $J^d=1$, the relations of $L_d(H)$, and $P_v=J^{b_v}$ for all $v$.
For $s=1$ we write $\Gamma_d(H)$, and $n_d(H)$ is the order of $J$ in this group. Then $n_d(H)$ divides $d$, and $Q_H(s)=0$ if and only if $s\,n_d(H)=0$ in $\Z_d$ (Lemma~\ref{lem:perfect}).
For $d=2$ and $s=1$ Arkhipov's theorem says that $Q_H(1)=0$ exactly for nonplanar $H$. For $d>2$ this fails already for $K_{3,3}$ and $K_5$, where $n_d=1$ for odd $d$. So two questions arise:
for which graphs is $n_d(H)=1$, and what is the value then?

\subsection{Results}
\begin{definition}\label{def:rigid}
$H$ is \emph{rigid at $v$} (for $d$) if the relations of $L_d(H)$ together with $P_w=1$ for all $w\ne v$ imply $P_v=1$. A connected graph with at least two vertices is
\emph{strongly rigid} if, for every edge $uv$, the relations of $L_d(H)$ together with $P_w=1$ for all $w\ne u,v$ imply $P_uP_v=1$.
\end{definition}
A strongly rigid graph is rigid at every vertex: add the relation $P_u=1$. A graph that is rigid at some vertex $v$ has $n_d(H)=1$: take $b_v=1$ and $b_w=0$ for $w\ne v$; then $J=P_v=1$.

For graphs $H_1,H_2$ let $H_1\vee_vH_2$ be their union if they have only the vertex $v$ in common, and $H_1\cup_eH_2$ if they have only the edge $e$ and its ends in common. The graph
$(H_1\cup_eH_2)-e$ is the \emph{2-sum}.

\begin{maintheorem}\label{thm:A}
\begin{enumerate}
\item The class of strongly rigid graphs is closed under connected minors with at least two vertices, one-vertex unions, unions along an edge, and connected 2-sums.
\item Let $d$ be odd. Every connected graph $H$ with at least two vertices and without a $K_{3,3}$ minor is strongly rigid, and so is $K_{3,3}$. Hence $n_d(H)=1$, and $\nutr(H,b)<1$ if $\sum_vb_v\ne0$.
\end{enumerate}
\end{maintheorem}

Theorem~\ref{thm:rigid} contains more details. For the graphs in (b) we also get an explicit lower bound for $Q_H(s)$ that depends only on $d$ and on the arrangement of the nonplanar parts of $H$ (Theorem~\ref{thm:quant}).

\begin{maintheorem}\label{thm:B}
Let $H=H_1\vee_vH_2$ with connected $H_1,H_2$. If $H_2$ is planar, then $Q_H(s)=Q_{H_1}(s)$ for all $d$ and $s$. In general $Q_H(s)$ is given by the explicit formula \eqref{eq:glue} in terms of the violation probabilities that are possible in $H_1$ and in $H_2$.
\end{maintheorem}

We say that a block of $H$ is \emph{of type $K$} if it becomes the simple graph $K$ after one edge of every class of parallel edges is kept.

\begin{maintheorem}\label{thm:C}
Let $3\mid d$, and let $H$ be a connected graph with $m$ vertices all of whose nonplanar blocks are of type $K_{3,3}$ or $K_5$. Suppose that $H$ has at most two nonplanar blocks, or that all of them have one common vertex.
Then $\nutr(H,b)=1-\frac1m$ whenever $\sum_vb_v$ is not divisible by $3$.
\end{maintheorem}

So scalar assignments are optimal here, and the classical, the finite-dimensional and the tracial values coincide, although infinitely many of these graphs are nonplanar. For more blocks in other positions we have bounds (Proposition~\ref{prop:several}).

\begin{maintheorem}\label{thm:D}
Let $2s\ne0$ in $\Z_d$. Then $Q_{K_{3,3}}(s)\ge\frac45$ and $Q_{K_5}(s)\ge\frac34$. If $3\nmid d$, then $Q_{K_{3,3}}(s)\ge\frac56$ and $Q_{K_5}(s)\ge\frac45$.
\end{maintheorem}

These bounds hold also for all graphs with one block of type $K_{3,3}$ or $K_5$ and planar other blocks. For $s\ne0$ and $2s=0$ we have $Q_H(s)=0$ for every connected nonplanar graph (Section~\ref{sec:bound}).

\begin{maintheorem}\label{thm:E}
\begin{enumerate}
\item For every odd $d>1$ the Wagner graph $V_8$ is minor-minimal among the connected graphs with at least two vertices that are not strongly rigid. It embeds in the projective plane.
\item For every odd $d$ the graphs $V_8$ and $K_6$, the Petersen graph and $K_{1,3,3}$ are rigid at every vertex.
\item For every odd $d$ we have $n_d(K_{3,5})=\gcd(3,d)$. If $3\mid d$, then every proper connected minor $H$ of $K_{3,5}$ has $n_d(H)=1$, and the smallest size of unitary matrices that satisfy the relations of $\Gamma_d(K_{3,5})$ with $J$ a scalar of order $3$ is $81$.
\item For every prime $p$ and every $n\ge2p-1$ we have $n_p(K_{3,n})=p$. So $\nutr(K_{3,n},b)=1$ for $d=p$ and every $b$.
\item $n_3(K_{1,2,2,2})=3$. If $d$ is odd and $3\mid d$, then $n_d(K_{1,2,2,2})\ne1$, and every proper connected minor $H$ of $K_{1,2,2,2}$ has $n_d(H)=1$.
\end{enumerate}
\end{maintheorem}

Slofstra and Zhang ask in \cite[Problem~3.12]{SlofstraZhang2024} whether there exist a connected graph with right-hand sides of sum $1$ and moduli $p,q$ with $2<p,q\le\infty$ such that $J$ has order $p$ for $d=p$, but order less than $q$ for $d=q$. The answer is affirmative: by (c), $K_{3,5}$ has $|J|=3$ for $p=3$ and $|J|=1$ for every prime $q\ge5$. We found no earlier published answer; see Section~\ref{sec:known} for related unpublished work. The equality $n_3(K_{1,2,2,2})=3$ in (e) was known; see the same section.

Rigidity at every vertex is preserved by connected minors and one-vertex unions, and it implies $n_d(H)=1$. Corollary~\ref{cor:class} gives a large class of further examples.

Theorem~\ref{thm:C} rests on certificates found by computer and checked in exact arithmetic, Theorem~\ref{thm:D} on certificates checked with integers and with ball arithmetic or floating-point numbers with error bounds, and Theorem~\ref{thm:E}(e) on matrices over $\mathbb F_3$ and planar covers checked by computer. The weaker bounds $Q_{K_{3,3}}(s)\ge\frac35$ and $Q_{K_5}(s)\ge\frac59$ for
$2s\ne0$ are proved by hand (Theorem~\ref{thm:k5bound}), and so are Theorems~\ref{thm:A}, \ref{thm:B} and~\ref{thm:E}(a)--(d).

\subsection{What is known}\label{sec:known}
\emph{Modulus $2$.} The square of Mermin and Peres~\cite{Mermin90,Peres90,Mermin93} and the star of Mermin~\cite{Mermin90,Mermin93} are the systems of $K_{3,3}$ and $K_5$ for $d=2$. Arkhipov~\cite{Arkhipov2012} studied the systems whose variables are the edges and whose
equations are the vertices of a graph, and showed that a connected graph with odd right-hand side admits an operator solution exactly when it is nonplanar.
Solution groups of linear systems were introduced by Cleve, Liu and Slofstra~\cite{CleveLiuSlofstra2017}, after Cleve and Mittal~\cite{CleveMittal2014}. Paddock, Russo, Silverthorne and Slofstra~\cite{PRSS2023}
gave a proof of Arkhipov's theorem by graph minors, which induce homomorphisms of solution groups that preserve $J$, and described the group of a disconnected graph~\cite[Lemma~2.6]{PRSS2023}.
Hossain~\cite{Hossain2026} studies the same graph systems for $d=2$ with the maximum over all states instead of tracial states. The excess over the classical value is then monotone under minors
\cite[Corollary~S15]{Hossain2026}, but it can grow when two planar graphs are glued at a vertex \cite[Proposition~S11(c)]{Hossain2026}; by Theorem~\ref{thm:B} this does not happen for traces. The word
``rigidity'' is used there for self-testing, which is unrelated to Definition~\ref{def:rigid}.
The system of two copies of $K_{3,3}$ with a common vertex is the glued magic square of Cui, Mehta, Mousavi and Nezhadi~\cite[Section~9]{CMMN2020}. Man\v{c}inska, Nielsen and Prakash
\cite[Definition~2.6]{MNP2021} define gluing for binary linear systems, and they describe the perfect and the nearly perfect strategies of the glued magic square \cite[Theorems~3.5 and~A.7]{MNP2021}.

Tracial values of systems of linear equations over $\Z_2$ are the subject of~\cite{ParityValues}. For graph systems with $d=2$ and $s=1$ the result is $\nutr=1-\frac1m$ if $H$ is planar and $\nutr=1$ otherwise.

\emph{General modulus.} Coladangelo and Stark~\cite[Theorem~5.1]{ColadangeloStark2017} proved $J^2=1$ for the systems of $K_{3,3}$ and $K_5$, so $n_d(K_{3,3})=n_d(K_5)=1$ for odd $d$. Qassim and Wallman showed that for a prime $d>2$ systems of the form of the square or of the pentagram, with arbitrary coefficients, have an operator solution only if they have a classical one
\cite[Theorems~6 and~7]{QassimWallman2020}. Slofstra and Zhang~\cite{SlofstraZhang2024} developed the general theory. They showed that the solution group of a connected graph depends only on the sum of the
right-hand sides \cite[Lemma~3.2]{SlofstraZhang2024}, that the argument with minors works for every modulus \cite[Lemma~3.7]{SlofstraZhang2024}, and that a planar $k$-fold cover forces $J^{ks}=1$ \cite[Lemma~3.10]{SlofstraZhang2024}.
They also proved that $J$ has full order for all simple graphs with minimum degree at least $4$ and no triangles, and for all with minimum degree at least $3$ and no cycles of length less than $6$
\cite[Theorem~1.3 and Example~1.5]{SlofstraZhang2024}, and they gave a graph with $J^2=1$ that has no finite planar cover \cite[Example~3.11]{SlofstraZhang2024}. To determine the forbidden minors for $d>2$ is an open problem
\cite[Problem~3.9]{SlofstraZhang2024}. Theorem~\ref{thm:A}(b) is a partial answer for odd $d$, and by Theorem~\ref{thm:E}(c),(e) the graphs $K_{3,5}$ and $K_{1,2,2,2}$ are two of the forbidden minors for the property $n_d=1$ if $d$ is odd and divisible by $3$. The first has vertices of degree $3$ and cycles of length $4$, and the second has triangles, so \cite[Theorem~1.3]{SlofstraZhang2024} does not apply to them.

The magic rectangles of~\cite{DDZ2026} are linear systems modulo odd primes with operator solutions. One of them, the $5\times6$ rectangle with $18$ nonempty cells in \cite[Section~2]{DDZ2026}, is a graph system. Its graph $E_2$ has $11$ vertices, arises from $K_{1,2,2,2}$ if four triangles are replaced by stars, and is also a minor-minimal graph that does not embed in the projective plane. Its operators have dimension $9$, so $n_3(E_2)=3$.
Slofstra and Zhang and the authors of~\cite{DDZ2026} refer to work in preparation by J.~van Dobben de Bruyn and D.~E.~Roberson on solution groups and Negami's conjecture. According to
\cite[Section~1]{DDZ2026} it concerns embeddability in the projective plane as an obstruction to operator solutions, the fact that graphs outside this class need not have such solutions, and finite-dimensional examples of linear systems for small odd primes; the smallest ones for $p=3$ are said to have dimension $81$. This is also the smallest dimension for $K_{3,5}$ by Theorem~\ref{thm:E}(c), so it is possibly the same system. We have not seen this work, and there may be an overlap with Theorem~\ref{thm:E}(c)--(e). According to Slofstra and Zhang, its authors independently posed a question similar to \cite[Problem~3.12]{SlofstraZhang2024}. For odd $d$ the
obstruction follows from the planar double cover of a graph in the projective plane~\cite{Negami1986} and \cite[Lemma~3.10]{SlofstraZhang2024}.

\emph{The graph $K_{1,2,2,2}$.} By the parity theorem of Archdeacon and Richter~\cite{ArchdeaconRichter1990} every $k$-fold planar cover of $K_{1,2,2,2}$ has even $k$, and $k\ge14$ by \cite[Theorem~1]{ANP2025}. Van Dobben de Bruyn announced, in joint work with Roberson, that $6\mid k$~\cite{DdBGEMS2025}. A written proof was posted by Correia~\cite{Correia2026}. It combines an explicit solution over $\Z_3$ with \cite[Lemma~3.10]{SlofstraZhang2024} and the parity theorem, so $n_3(K_{1,2,2,2})=3$ was known. Our matrices give another proof. A computer-assisted proof of Negami's conjecture was recently posted by Gajjala~\cite{Gajjala2026}; it would imply that $K_{1,2,2,2}$ has no finite planar cover at all. We have not checked it and do not use it.

\emph{Graph theory and operator algebras.} Graphs without a $K_{3,3}$ minor are built from planar graphs and copies of $K_5$ by sums over at most two vertices (Wagner~\cite{Wagner1937}, Hall~\cite{Hall1943}; see~\cite[Theorem~1.2]{Thomas1999}).
Decompositions of 2-connected graphs into 3-connected components are due to Tutte~\cite{Tutte1966}. For planar covers see Negami~\cite{Negami1986} and the survey~\cite{Hlineny2010}. For gluing we use amalgamated free products of
tracial von Neumann algebras, which are due to Voiculescu~\cite{Voiculescu1985} and Popa~\cite{Popa1993}.

\emph{What is proved here.} The equalities $n_d=1$ for planar graphs, for $K_{3,3}$ and for $K_5$ with odd $d$, and the divisibility of $n_d$ along minors, are contained in the papers quoted above; we give short proofs where we need a stronger
statement. In the literature we found no results on rigidity in the sense of Definition~\ref{def:rigid}, on the order of $J$ or the tracial value of glued graphs for $d>2$, on $n_d(K_{3,n})$ for odd $d$ and $n\ge5$, or on tracial values of graph systems for $d>2$.

\subsection{Organization}
Sections~\ref{sec:basic} and~\ref{sec:order} contain basic lemmas and facts on $n_d(H)$. Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:C} and~\ref{thm:D} are proved in Sections~\ref{sec:rigid}, \ref{sec:gluing}, \ref{sec:several} and~\ref{sec:bound}, and Theorem~\ref{thm:E} is proved in Section~\ref{sec:proj} for (a),(b) and in Section~\ref{sec:k3n} for (c)--(e). Section~\ref{sec:edge} treats gluing along an edge, Section~\ref{sec:exact} contains the certificates for $d=3$, and Section~\ref{sec:data} describes the data and open questions.

\section{Basic lemmas}\label{sec:basic}

Reversing the orientation of $e$ and replacing $x_e$ by $x_e^{-1}$ changes nothing, so we may orient the edges as we like. Multiplying $x_e$ by a power of $\om$ (in $\cA(H)$) or of $J$ (in $\Gamma_d(H,b)$) moves a part of $b$ from one end of $e$ to the other. As $H$ is
connected, $Q_H$ and, up to an isomorphism that fixes $J$, the group $\Gamma_d(H,b)$ depend only on $s=\sum_vb_v$. This is \cite[Lemma~3.2]{SlofstraZhang2024} for the group. In particular we may put the whole sum at one vertex.

\begin{lemma}\label{lem:perfect}
$Q_H(s)=0$ if and only if $s\,n_d(H)=0$ in $\Z_d$.
\end{lemma}
\begin{proof}
Let $n=n_d(H)$ and let $b^1$ have sum $1$; we may take $b=sb^1$. If $Q_H(s)=0$ is attained by $\tau$, then in the von Neumann algebra of the GNS representation, where the trace is faithful, $P_v=\om^{b_v}=(\om^s)^{b^1_v}$ for all $v$. So $J\mapsto\om^s$ extends to
a homomorphism of $\Gamma_d(H)$ into the unitary group, and $\om^{sn}=1$. Conversely, let $\om^{sn}=1$. Then there is a character $\chi$ of the cyclic group $\langle J\rangle$ of order $n$ with $\chi(J)=\om^s$. Since $J$ is central, the function on $\Gamma_d(H)$ that is
$\chi$ on $\langle J\rangle$ and $0$ elsewhere is a tracial state on the group algebra. In its GNS representation $P_v=\om^{sb^1_v}$, so $Q_H(s)=0$.
\end{proof}

\begin{lemma}\label{lem:meet}
Let $(M,\tau)$ be a von Neumann algebra with a faithful normal tracial state, let $W_1,\dots,W_k,C$ be unitaries in $M$, and let $\lambda$ be a scalar.
\begin{enumerate}
\item If $W=W_1\cdots W_k$, then $\Prb(W\ne1)\le\sum_i\Prb(W_i\ne1)$.
\item If $W=CW_1\cdots W_k$, then $\Prb(C=\lambda)\ge\Prb(W=\lambda)-\sum_i\Prb(W_i\neq1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
A vector fixed by every $W_i$ is fixed by $W_1\cdots W_k$. If moreover $W\xi=\lambda\xi$ in (b), then $C\xi=\lambda\xi$. For projections $p_i$ we have $\tau(1-\bigwedge_ip_i)\le\sum_i\tau(1-p_i)$. Apply this to the spectral projections in question.
\end{proof}
We shall use that $\Prb(W_i\ne1)$ does not change if $W_i$ is replaced by a conjugate or by its inverse.

\begin{lemma}\label{lem:word}
Let $G$ be a connected plane multigraph, possibly with loops. In the free group on $E(G)$ let $W_v$ be the word read clockwise around $v$, where every end of an edge $e$ gives $x_e$ or $x_e^{-1}$, with opposite signs at its two ends. Then a product
of suitable conjugates of the $W_v$, each vertex used exactly once, equals $1$.
\end{lemma}
\begin{proof}
Induction on the number of vertices. If $e=uv$ is not a loop, then up to conjugation $W_u=\alpha x_e$ and $W_v=x_e^{-1}\beta$, so $W_uW_v=\alpha\beta$ is the word of the vertex obtained by contracting $e$, and the contracted graph is again plane and connected. If
there is one vertex, all edges are loops, and they do not cross. An innermost loop $f$ gives two adjacent letters $x_f^{\pm1},x_f^{\mp1}$; cancel them and repeat.
\end{proof}
In $L_d(G)$ the letters at a vertex commute, so the lemma applies to the elements $P_v$, with the empty product for a graph with one vertex and no edges.

\begin{lemma}\label{lem:minor}
Let $H'$ be a connected minor of $H$, with loops removed. Then $Q_H(s)\le Q_{H'}(s)$ for all $s$, and $n_d(H')$ divides $n_d(H)$.
\end{lemma}
\begin{proof}
For the statement on $n_d$ see also \cite[Lemma~3.7]{SlofstraZhang2024}. Since $H$ and $H'$ are connected, the vertices that are not in a branch set can be added to branch sets one after another. So $H'$ arises from $H$ by contracting edges and deleting edges. If all contractions are done first, then
all graphs in between are connected. Loops can be deleted at once, because a loop contributes $x_ex_e^{-1}=1$ to $P_v$. So it suffices to consider two steps: the deletion of an edge, and the contraction of an edge $e=uv$ to a vertex $w$ after the
edges parallel to $e$ have been deleted.

For a deleted edge put $X_e=1$. For a contraction let operators $X_f$ for $H/e$ be given, and let $e$ leave $u$. Define $X_e$ as $\om^{b_u}$ times the inverse of the product of the other signed edges at $u$. Then $P_u=\om^{b_u}$ and $P_v=\om^{-b_u}P_w$. All other edges at $u$ and $v$
were at $w$, so $X_e$ commutes with them, and $X_e^d=1$. Hence $q_u=0$ and $q_v=q_w$ for $b_w=b_u+b_v$. This gives $Q_H(s)\le Q_{H'}(s)$. The same formulas with powers of $J$ instead of $\om$ define a homomorphism $\Gamma_d(H)\to\Gamma_d(H')$ with $J\mapsto J$.
\end{proof}

\begin{lemma}\label{lem:sd}
\begin{enumerate}
\item $Q_{H}(ks)=Q_H(s)$ for every unit $k$ of $\Z_d$. In particular, for prime $d$ the number $Q_H(s)$ is the same for all $s\ne0$.
\item If $d'$ divides $d$, then $Q_{H,d}(s)\ge Q_{H,d'}(s\bmod d')$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Replace every $x_e$ by $x_e^k$; then $P_v=\om^{b_v}$ if and only if $P_v^k=\om^{kb_v}$. (b) Replace $x_e$ by $x_e^{d/d'}$, whose order divides $d'$. The equality $P_v\xi=\om^{b_v}\xi$ implies $P_v^{d/d'}\xi=e^{2\pi ib_v/d'}\xi$, so no equation is violated with larger probability.
\end{proof}

\begin{lemma}\label{lem:simple}
Let $H$ be a connected graph, possibly with loops and parallel edges, and let $H^\circ$ be the simple graph obtained by removing the loops and keeping one edge of every class of parallel edges. Then $Q_H(s)=Q_{H^\circ}(s)$ for all $d$ and $s$.
\end{lemma}
\begin{proof}
Loops can be ignored. Lemma~\ref{lem:minor} gives $Q_H\le Q_{H^\circ}$. Conversely, let $\tau$ be a tracial state on $\cA(H)$. For an edge $e=uv$ of $H^\circ$ let $y_e$ be the product of all edges of $H$ between $u$ and $v$, each oriented from $u$ to $v$. These edges commute, so
$y_e^d=1$, and $y_e$ commutes with all edges at $u$ and at $v$. The products \eqref{eq:Pv} formed with the $y_e$ are the original ones. So $\tau$ defines a tracial state on $\cA(H^\circ)$ with the same probabilities $q_v$.
\end{proof}

\section{The order of \texorpdfstring{$J$}{J} and planar covers}\label{sec:order}

This section collects facts on $n_d(H)$. The statements on $n_d(H)$ in Propositions~\ref{prop:cover} and~\ref{prop:known} are known or follow at once from known results; the inequality for $Q_H$ in Proposition~\ref{prop:cover} and the examples at the end of the section, except those with a reference, are not taken from the literature. A \emph{$k$-fold cover} $\varphi\colon K\to H$ is a map of graphs that is bijective on the edge ends at every vertex and has $k$ vertices over
every vertex of $H$.

\begin{proposition}\label{prop:cover}
Let $H$ have a planar $k$-fold cover. Then $n_d(H)$ divides $k$, and $Q_H(s)\ge\frac1k$ whenever $ks\ne0$ in $\Z_d$. In particular:
\begin{enumerate}
\item If $H$ is planar, then $n_d(H)=1$ and $\nutr(H,b)=1-\frac1m$ for all $d$ and all $b$ with $\sum_vb_v\ne0$.
\item If $H$ embeds in the projective plane and $2s\ne0$, then $1-\frac1m\le\nutr(H,b)\le1-\frac1{2m}$.
\end{enumerate}
\end{proposition}
\begin{proof}
The first statement is \cite[Lemma~3.10]{SlofstraZhang2024}; it also follows from the argument below. Let $\varphi\colon K\to H$ be the cover, with the lifted orientation. Every component $K_j$ of $K$ is a planar cover of $H$ with some multiplicity $k_j$, and $\sum_jk_j=k$.
Edges of $K$ with a common vertex are mapped to edges with a common vertex. So Lemma~\ref{lem:word}, applied to $K_j$ and mapped by $x_{\tilde e}\mapsto x_{\varphi(\tilde e)}$, shows that a product of conjugates of the $P_v$, each $v\in V(H)$ used $k_j$ times, equals $1$ in $L_d(H)$.
In $\Gamma_d(H)$ this product is $J^{k_j}$, so $J^{k}=1$. If $ks\ne0$, then $k_js\ne0$ for some $j$. For a tracial state on $\cA(H)$ the same product formed with the elements $W_v=\om^{-b_v}P_v$ is the scalar $\om^{-k_js}\ne1$. Lemma~\ref{lem:meet}(a) gives
$1\le k_j\sum_v\Prb(W_v\ne1)=k_j\sum_vq_v$, and $k_j\le k$.

(a) is the case $k=1$, together with $Q_H(s)\le1$. (b) The preimage of an embedded graph under the two-fold cover of the projective plane by the sphere is a planar two-fold cover.
\end{proof}

\begin{proposition}[known]\label{prop:known}
\begin{enumerate}
\item If $d$ is even and $H$ is connected and nonplanar, then $n_d(H)$ is even.
\item If $H$ is nonplanar and embeds in the projective plane, then $n_d(H)=\gcd(2,d)$.
\item If $H$ has a connected simple minor with at least one edge that has minimum degree at least $4$ and no triangles, or minimum degree at least $3$ and no cycles of length less than $6$, then $n_d(H)=d$ and $\nutr(H,b)=1$ for every $b$. This holds for $K_{4,4}$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By Arkhipov's theorem \cite{Arkhipov2012,PRSS2023} there are operators $X_e$ with $X_e^2=1$, commuting as required, and $P_v=(-1)^{b_v}$ for a vector $b$ of integers with $\sum_vb_v=1$. As $d$ is even, $X_e^d=1$, and $J\mapsto-1$ defines a homomorphism of $\Gamma_d(H)$. Hence
$(-1)^{n_d(H)}=1$. (b) By Proposition~\ref{prop:cover} with $k=2$ the number $n_d(H)$ divides $2$, and it divides $d$. Now use (a). (c) This is \cite[Theorem~1.3]{SlofstraZhang2024} together with Lemmas~\ref{lem:minor} and~\ref{lem:perfect}.
\end{proof}

For odd $d$ and $s\ne0$ the graphs $K_{3,3}$ and $K_5$, which embed in the projective plane, have $n_d=1$ and $\frac12\le Q\le1$ by Proposition~\ref{prop:cover}; Theorem~\ref{thm:D} improves the lower bound. An explicit planar two-fold cover of $K_{3,3}$ is the hexagonal prism.
By \cite[Example~3.11]{SlofstraZhang2024} covers do not explain all cases in which $n_d(H)<d$. Further examples are $K_{3,3}\vee K_{3,3}$, $K_{3,3}\vee K_5$ and $K_5\vee K_5$. They have no finite planar cover \cite[Theorem~5]{Hlineny2010}; they are also among the minor-minimal graphs that do not embed in the projective plane
\cite{Archdeacon1981,GHW1979}, and by Theorem~\ref{thm:rigid} their $n_d$ is $1$ for all odd $d$. Two other graphs in that list behave differently: $n_3(K_{3,5})=n_3(K_{1,2,2,2})=3$ by Theorem~\ref{thm:K35} and Proposition~\ref{prop:K1222}; for $K_{1,2,2,2}$ see also~\cite{Correia2026}.

\section{Rigidity: proof of Theorem \texorpdfstring{\ref{thm:A}}{A}}\label{sec:rigid}

Throughout this section relations are meant in the group $L_d(H)$ with additional relations $P_w=1$. We say that a vertex $w$ is \emph{satisfied} if the relation $P_w=1$ has been imposed or derived, and that the other vertices are \emph{free}.
So $H$ is rigid at $v$ if $P_v=1$ holds whenever only $v$ is free, and strongly rigid if $P_uP_v=1$ holds whenever only the ends $u,v$ of an edge are free. A closure property is proved by constructing, from given elements
that satisfy the relations for one graph, elements that satisfy them for another graph.

\begin{theorem}\label{thm:rigid}
Let $d\ge2$.
\begin{enumerate}
\item The class of strongly rigid graphs is closed under connected minors with at least two vertices, one-vertex unions, unions along an edge, and connected 2-sums. Hence a connected graph with at least
two vertices is strongly rigid if and only if all its blocks are, and a 2-connected graph is strongly rigid if and only if all its 3-connected components in the sense of Tutte are.
\item Connected planar graphs with at least two vertices are strongly rigid for every $d$. The graphs $K_{3,3}$ and $K_5$ are strongly rigid for every odd $d$.
\item Let $d$ be odd. Every connected graph without a $K_{3,3}$ minor and with at least two vertices is strongly rigid. So $n_d(H)=1$, and $\nutr(H,b)<1$ if $\sum_vb_v\ne0$.
Every graph that is minor-minimal among the connected graphs with at least two vertices that are not strongly rigid is simple, 3-connected, and contains $K_{3,3}$ as a proper minor.
\item If $H_2$ is strongly rigid, then $n_d(H_1\cup_eH_2)=n_d(H_1)$ for every connected $H_1$. If $H_2-e$ is connected, then the same holds for the 2-sum.
\end{enumerate}
\end{theorem}
Theorem~\ref{thm:A} consists of (a), (c) and the statement of (b) on $K_{3,3}$. For even $d$ only planar graphs are strongly rigid, since $n_d(H)$ is even for connected nonplanar $H$ by Proposition~\ref{prop:known}(a).

\begin{proof}[Proof of Theorem~\ref{thm:rigid}\textup{(a)}]
\emph{Minors.} As in the proof of Lemma~\ref{lem:minor} it suffices to delete one edge or to contract one edge, with connected graphs in between; none of them has fewer vertices than the
minor. For a deleted edge put $X_e=1$. Let $e=uv$ be contracted to $w$, the edges parallel to $e$ being deleted first, and let operators for $H/e$ be
given that satisfy all vertices except the ends $x,y$ of an edge $f$. Define $X_e$ by $P_u=1$, as in Lemma~\ref{lem:minor}; then $P_v=P_w$. If
$w\notin\{x,y\}$, then $P_v=1$, and strong rigidity of $H$ gives $P_xP_y=1$. If $f=wy$, then in $H$ the edge $f$ joins $y$ to $u$ or to $v$, say to $v$ (otherwise
exchange $u$ and $v$). All vertices of $H$ other than $v,y$ are satisfied, so $P_wP_y=P_vP_y=1$.

\emph{One-vertex unions.} Let $f=xy$ be an edge of $H_1$ and let all vertices other than $x,y$ be satisfied. Write $P_v=P_v'P_v''$ for the parts in $H_1$ and
$H_2$. In $H_2$ all vertices except possibly $v$ are satisfied and $H_2$ is rigid at $v$, so $P_v''=1$ and $P_v=P'_v$. Now use $H_1$.

\emph{Unions along $e=uv$.} Let $f=xy$ be an edge of $H_1$ (possibly $f=e$), and let all vertices other than $x,y$ be satisfied. Let $T_u,T_v$ be the signed
products of the edges of $H_2-e$ at $u$ and at $v$. In $H_2$ all vertices other than $u,v$ are satisfied, so $(x_eT_u)(x_e^{-1}T_v)=1$, where $e$ is oriented from
$u$ to $v$. Since $x_e$ commutes with $T_u$, we get $T_uT_v=1$. The element $T_u$ commutes with all edges at $u$, and $T_v=T_u^{-1}$ commutes with all edges at $v$.
Put $x_e'=x_eT_u$. Then $x_e'^{\,d}=1$, $x_e'$ commutes with all edges of $H_1$ at $u$ and at $v$, and the products of $H_1$ at $u$ and $v$ formed with $x_e'$
instead of $x_e$ are the products $P_u$, $P_v$ of the union, because $x_e'^{\,-1}=x_e^{-1}T_v$. Hence strong rigidity of $H_1$ gives $P_xP_y=1$. Edges of $H_2$
are treated in the same way. The 2-sum is a minor of the union.

\emph{Decompositions.} A connected graph arises from its blocks by one-vertex unions. A 2-connected graph arises by 2-sums from its 3-connected components, which
are simple 3-connected graphs, cycles and bundles of parallel edges. All graphs in between are connected.
Blocks and 3-connected components are minors \cite{Tutte1966}, so the converse implications follow from the closure under minors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}\textup{(b)}, planar graphs]
Draw $G$ on the sphere, let $e=uv$, and let all other vertices be satisfied. Write $P_u=x_e\alpha$ and $P_v=x_e^{-1}\beta$, where $\alpha$ and $\beta$ are read
clockwise, starting just after $e$. If $f$ joins $u$ to a vertex $w\ne u,v$ (the case of $v$ is the same), then $P_w=1$ says that the letter $x_f^{\pm1}$ in $\alpha$ equals the word of the other
letters at $w$, read clockwise and starting just after $f$. Replacing the letter by this word is the contraction of $f$; the elements $\alpha,\beta$ do not change.
Since $G$ is connected, all vertices can be absorbed into $u$ or $v$ in this way. What remains is a plane graph with two vertices, the edge $e$, edges
$f_1,\dots,f_k$ parallel to it, and loops. One side of a loop contains neither $e$ nor the other vertex; an innermost loop on that side gives two adjacent inverse
letters in $\alpha$ or in $\beta$. After all cancellations $\alpha=x_{f_1}^{\pm1}\cdots x_{f_k}^{\pm1}$, and $\beta$ is the formal inverse of this word, since the
cyclic orders at the two vertices are opposite. So $\alpha\beta=1$. As $x_e$ commutes with $\alpha$, $P_uP_v=\alpha\beta=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}\textup{(b)}, $K_{3,3}$]
Let $x_{ij}$ be the edge between row $i$ and column $j$, with sign $+$ in the row and $-$ in the column. By symmetry let row $3$ and column $3$ be free. Put
$a,b,c,e=x_{11},x_{12},x_{21},x_{22}$; both $a$ and $e$ commute with $b$ and $c$. The four satisfied vertices give
\[ x_{13}=(ab)^{-1},\quad x_{23}=(ce)^{-1},\quad x_{31}=(ac)^{-1},\quad x_{32}=(be)^{-1}. \]
Define $z$ by $bc=cb\,z$. From $[x_{13},x_{23}]=1$ we get $ab\cdot ce=ce\cdot ab$, that is $bc\cdot ae=cb\cdot ea$, so $z=ea(ae)^{-1}$. The definition shows that $z$
commutes with $a,e$; the last formula shows that it commutes with $b,c$. So $z$ is central, and $ea=z\,ae$. From $[x_{31},x_{32}]=1$ we get
$cb\cdot ae=bc\cdot ea=z^2\,cb\cdot ae$, so $z^2=1$. Also $c^{-1}bc=bz$ gives $z^d=1$. For odd $d$ we get $z=1$, the elements $a,b,c,e$ commute, and
$x_{31}x_{32}=(abce)^{-1}=x_{13}x_{23}$. Hence the product of the two free vertices is $x_{31}x_{32}x_{33}(x_{13}x_{23}x_{33})^{-1}=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}\textup{(b)}, $K_5$]
Let $u,v$ be free and $1,2,3$ the other vertices. Let $p,q,r$ be the elements of the edges $1\to2$, $2\to3$, $3\to1$, and $f_i,g_i$ those of $i\to u$, $i\to v$.
Then $p,q,r$ commute with each other, $p$ commutes with $f_1,f_2$, $q$ with $f_2,f_3$, and $r$ with $f_3,f_1$; the $f_i$ commute with each other, and so do the
$g_i$. The satisfied vertices give
\[ g_1^{-1}=f_1pr^{-1},\qquad g_2^{-1}=f_2qp^{-1},\qquad g_3^{-1}=f_3rq^{-1}. \]
In $[g_1,g_2]=1$ the element $p$ cancels: $f_1r^{-1}f_2q=f_2qf_1r^{-1}$. Multiply by $r$ on both sides; since $r$ commutes with $f_1$ and $q$ with $f_2$, this reads
$f_1f_2\,qr=rq\,f_2f_1$, that is $f_1q\cdot f_2r=qf_1\cdot rf_2$. Hence
\[ z_1:=f_1^{-1}q^{-1}f_1q=rf_2(f_2r)^{-1}. \]
The first expression commutes with $f_2,f_3,r,p$, the second with $f_1,q$; so $z_1$ is central in the group generated by the $f_i$ and $p,q,r$, which contains the
$g_i$. The cyclic symmetry gives central elements $z_2=f_2^{-1}r^{-1}f_2r$ and $z_3=f_3^{-1}p^{-1}f_3p$. From $rf_2=z_1f_2r$ we get $z_2=z_1^{-1}$, and cyclically
$z_3=z_2^{-1}$, $z_1=z_3^{-1}$. So $z_1=z_1^{-1}$. Also $f_1^{-1}q^{-1}f_1=z_1q^{-1}$ gives $z_1^d=1$. For odd $d$ all $z_i=1$, all elements commute, and
$(g_1g_2g_3)^{-1}=f_1f_2f_3$. The edge $uv$ cancels in $P_uP_v$, which is therefore $(f_1f_2f_3)^{-1}(g_1g_2g_3)^{-1}=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}\textup{(c)}, \textup{(d)}]
(c) Blocks and 3-connected components of $H$ are minors of $H$, so they have no $K_{3,3}$ minor. A simple 3-connected graph without a $K_{3,3}$ minor is planar or
$K_5$ \cite{Wagner1937,Hall1943}, \cite[Theorem~1.2]{Thomas1999}. Now use (a) and (b), and the remarks after Definition~\ref{def:rigid}; $\nutr(H,b)<1$ follows from Lemma~\ref{lem:perfect}. Let $H$ be minor-minimal among the connected graphs that are not strongly
rigid. By (a) it is its own only 3-connected component, and it is not planar, so it is simple and 3-connected. It has a $K_{3,3}$ minor, and $H\ne K_{3,3}$ by (b).

(d) Put the sum $1$ on vertices of $H_1$. In $\Gamma_d(H_1\cup_eH_2)$ all vertices of $H_2$ other than $u,v$ have the relation $P_w=1$, so, as in (a), $T_uT_v=1$,
and $x_e\mapsto x_eT_u$, $x_f\mapsto x_f$ for the other edges, $J\mapsto J$ is a homomorphism $\Gamma_d(H_1)\to\Gamma_d(H_1\cup_eH_2)$. For the 2-sum compose it with
$x_e\mapsto1$. So the order of $J$ in the larger graph divides $n_d(H_1)$. Conversely $H_1$ is a minor of both graphs: split the vertices of the connected graph
$H_2$ (or $H_2-e$) into two connected sets containing $u$ and $v$, contract them, and keep one edge between them. Use Lemma~\ref{lem:minor}.
\end{proof}

\section{Gluing at a vertex: proof of Theorem \texorpdfstring{\ref{thm:B}}{B}}\label{sec:gluing}

Fix a vertex $v$ of $H$. For a tracial state on $\cA(H)$ put $p(a)=\Prb(P_v=\om^a)$ and $c=\sum_{w\ne v}\Prb(P_w\ne1)$. Let $\cF(H,v)$ be the set of all pairs $(c,p)$, the \emph{profiles} of $H$ at $v$, and
let $\kappa_v(H)\in[1,\infty]$ be the least $\kappa\ge1$ with $1-p(0)\le\kappa c$ on $\cF(H,v)$. The set $\cF(H,v)$ is convex and compact, because it is the image of the set of tracial states under a continuous affine map. It contains $(0,\delta_0)$, the profile of
the trivial character $x_e\mapsto1$. If the whole sum $s$ is put at $v$, then \eqref{eq:value} becomes
\begin{equation}\label{eq:Qprofile}
Q_H(s)=\min_{(c,p)\in\cF(H,v)}\bigl(c+1-p(s)\bigr).
\end{equation}

\begin{theorem}\label{thm:glue}
Let $H=H_1\vee_vH_2$ with connected $H_1,H_2$. Then for all $d$ and $s$
\begin{equation}\label{eq:glue}
Q_H(s)=\min\Bigl(c_1+c_2+1-\sum_{a\in\Z_d}\min\{p_1(a),p_2(s-a)\}\Bigr),
\end{equation}
where the minimum is over $(c_i,p_i)\in\cF(H_i,v)$, $i=1,2$. Moreover:
\begin{enumerate}
\item If $H_2$ is planar, then $Q_H(s)=Q_{H_1}(s)$.
\item If $\kappa=\kappa_v(H_1)<\infty$, then $Q_{H_2}(s)/\kappa\le Q_H(s)\le Q_{H_2}(s)$. The number $\kappa_v(H_1)$ is finite if and only if $H_1$ is rigid at $v$.
\item If $d$ is prime, then $n_d(H)=1$ if and only if $n_d(H_1)=n_d(H_2)=1$ and at least one of $H_1,H_2$ is rigid at $v$.
\end{enumerate}
\end{theorem}
Theorem~\ref{thm:B} is \eqref{eq:glue} together with (a).

\begin{proof}
\emph{Formula, $\ge$.} Put the whole sum $s$ at $v$. A tracial state on $\cA(H)$ restricts to $\cA(H_1)$ and $\cA(H_2)$. The parts $P',P''$ of $P_v$ commute, and the event
$P'P''=\om^s$ is the disjoint union of the events $P'=\om^a$, $P''=\om^{s-a}$, whose probabilities are at most $\min\{p_1(a),p_2(s-a)\}$.

\emph{Formula, $\le$.} Let $\tau_i$ have the profile $(c_i,p_i)$, let $(M_i,\tau_i)$ be the von Neumann algebra of its GNS representation, and let $B_i\subset M_i$ be generated by the
edges of $H_i$ at $v$. These are finitely many commuting unitaries of order dividing $d$, so $B_i=L^\infty(\mu_i)$ for a measure $\mu_i$ of full support on a finite set. There is a probability
measure $\pi$ on $\Z_d\times\Z_d$ with marginals $p_1,p_2$ and mass $\min\{p_1(a),p_2(s-a)\}$ at each point $(a,s-a)$: place these masses and distribute the remaining marginals as a normalized product,
which vanishes on these points because at each of them one of the remainders is zero. Lift $\pi$ to a measure $\sigma$ with marginals $\mu_1,\mu_2$ by making the two
coordinates conditionally independent given $(a,a')$. Then $N=L^\infty(\sigma)$ contains $B_1$ and $B_2$ with their traces. The amalgamated free product
$M=(M_1*_{B_1}N)*_{B_2}M_2$ with respect to the trace-preserving conditional expectations is a finite von Neumann algebra with a normal faithful trace that extends the given ones \cite{Voiculescu1985,Popa1993}. In $M$ the
edges at $v$ lie in the commutative algebra $N$, and all other relations hold in $M_1$ or $M_2$. So $M$ defines a tracial state on $\cA(H)$ with the required value.

(a) By Lemma~\ref{lem:word}, $P_v^{-1}$ is in $L_d(H_2)$ a product of conjugates of the $P_w$, $w\in V(H_2)\setminus\{v\}$, each used once. Lemma~\ref{lem:meet} gives $1-p(0)\le c$ on $\cF(H_2,v)$, so
$\kappa_v(H_2)=1$. Now use (b) with $H_1$ and $H_2$ exchanged.

(b) Upper bound: Lemma~\ref{lem:minor}. For the lower bound let $x$ be the value in \eqref{eq:glue} for some pair of profiles. The sum of minima is at most $1$, so $x\ge c_1$. It is also at most
$p_2(s)+\sum_{a\ne0}p_1(a)\le p_2(s)+\kappa c_1$, so $x\ge c_2+1-p_2(s)-(\kappa-1)c_1\ge Q_{H_2}(s)-(\kappa-1)x$. If $H_1$ is rigid at $v$, then $P_v$ is in $L=L_d(H_1)$ a product of $N$ conjugates of elements
$P_w^{\pm1}$, $w\ne v$, and Lemma~\ref{lem:meet} gives $\kappa\le\max(1,N)$. If $H_1$ is not rigid at $v$, the canonical trace of $L/\langle\!\langle P_w:w\ne v\rangle\!\rangle$ has $c=0$ and
$p(0)<1$.

(c) If $n_d(H)=1$, then $n_d(H_i)=1$ by Lemma~\ref{lem:minor}. If neither $H_i$ is rigid at $v$, then $P_v$ has order $d$ in the quotient just used, because $d$ is prime, and the canonical traces give the profiles
$c_i=0$, $p_i\equiv1/d$. By \eqref{eq:glue} $Q_H(s)=0$ for all $s$, that is $n_d(H)=d$. Conversely, let $H_1$ be rigid at $v$ and $n_d(H_2)=1$. Put the sum $1$ at $v$. In $\Gamma_d(H)$ the part of $P_v$ in $H_1$ is
$1$, so $\Gamma_d(H_2)$ maps to $\Gamma_d(H)$ with $J\mapsto J$, and $J=1$.
\end{proof}

\begin{corollary}\label{cor:oneblock}
Let $H$ be connected and let all blocks of $H$ but one, $K$, be planar. Then $Q_H(s)=Q_K(s)$ for all $d$ and $s$.
\end{corollary}
\begin{proof}
$H$ arises from $K$ by attaching at some vertices $w$ of $K$ connected graphs $G_w$ with planar blocks. Such $G_w$ are planar. Apply Theorem~\ref{thm:glue}(a) to them one after another.
\end{proof}

\section{Gluing along an edge}\label{sec:edge}

For a one-vertex union the value is determined by the profiles of the two graphs (Theorem~\ref{thm:glue}). In this section we study unions $H_1\cup_eH_2$ and 2-sums. All graphs have at least two vertices. For an edge $e=uv$ of a connected graph $H$, oriented from $u$ to $v$, we write
\[ P_u=x_eS,\qquad P_v=x_e^{-1}T, \]
where $S$ and $T$ are the products of the other signed edges at $u$ and at $v$. Since $x_e$ commutes with $S$, we have $P_uP_v=ST$.

\subsection{The exact formula}
Let $H=H_1\cup_eH_2$ with $e=uv$. Let $D$ be the subgraph of $H$ formed by the edges that have an end in $\{u,v\}$, and let $D_i=D\cap H_i$. So $D_1$ and $D_2$ have only the edge $e$ and its ends in common. A tracial state on $\cA(H_i)$ or on $\cA(D)$ defines a tracial state on $\cA(D_i)$ by
the homomorphisms $\cA(D_i)\to\cA(H_i)$, $\cA(D_i)\to\cA(D)$ that map edges to edges; we call it the restriction to $D_i$.

\begin{theorem}\label{thm:edgeformula}
Let $\tau_1,\tau_2$ be tracial states on $\cA(H_1),\cA(H_2)$ and $\sigma$ a tracial state on $\cA(D)$. There is a tracial state on $\cA(H)$ that restricts to $\tau_1$, $\tau_2$ and $\sigma$ if and only if $\sigma$ and $\tau_i$ have the same restriction to $D_i$ for $i=1,2$. Hence
\begin{equation}\label{eq:edgeformula}
Q_H(s)=\min_{(\tau_1,\tau_2,\sigma)}\Bigl(c_1+c_2+\Prb_\sigma(P_u\ne\om^s)+\Prb_\sigma(P_v\ne1)\Bigr),\qquad c_i=\sum_{w\in V(H_i)\setminus\{u,v\}}\Prb_{\tau_i}(P_w\ne1),
\end{equation}
where the minimum is over all triples with these equal restrictions. If the 2-sum is connected, the same holds for it with $H_i,D,D_i$ replaced by $H_i-e,D-e,D_i-e$.
\end{theorem}
\begin{proof}
The condition is necessary. Conversely, let $M_1,M_2,N$ be the von Neumann algebras of the GNS representations of $\tau_1,\tau_2,\sigma$, with their faithful traces. The edges of $D_i$ generate a von Neumann subalgebra of $M_i$ and one of $N$. Since the restrictions agree, these two algebras are
isomorphic by a trace-preserving map that fixes the edges; call them $B_i$. The amalgamated free product $M=(M_1*_{B_1}N)*_{B_2}M_2$ with respect to the trace-preserving conditional expectations is a finite von Neumann algebra with a normal faithful trace that extends the given ones \cite{Voiculescu1985,Popa1993}.
Let $f,g$ be edges of $H$ with a common vertex. If both lie in $H_1$ or both in $H_2$, they commute in $M_1$ or $M_2$. Otherwise the common vertex is $u$ or $v$, so both belong to $D$ and commute in $N$. So $M$ defines a tracial state on $\cA(H)$ with the required restrictions. If the whole
sum $s$ is put at $u$, then \eqref{eq:edgeformula} is \eqref{eq:value}; the minimum is attained because it is attained in \eqref{eq:value}. The proof for the 2-sum is the same.
\end{proof}

Here $\sigma$ is needed: the edges at $u$ and those at $v$ generate a noncommutative algebra already for each $H_i$, and we do not know a description of the compatible pairs $(\tau_1,\tau_2)$.
So we look for quantities that can be controlled without $\sigma$.

\subsection{The edge constant}
For an edge $e=uv$ of a connected graph $H$ let $\kappa_e(H)\in[1,\infty]$ be the least $\kappa\ge1$ such that
\begin{equation}\label{eq:kappae}
\Prb(P_uP_v\ne1)\le\kappa\sum_{w\ne u,v}\Prb(P_w\ne1)\qquad\text{for all tracial states on }\cA(H).
\end{equation}

\begin{theorem}\label{thm:kappae}
Let $H$ be connected and $e=uv$ an edge of $H$.
\begin{enumerate}
\item $\kappa_e(H)$ is finite if and only if the relations of $L_d(H)$ and $P_w=1$ for $w\ne u,v$ imply $P_uP_v=1$. So $H$ is strongly rigid if and only if $\kappa_e(H)<\infty$ for all $e$.
\item $\kappa_u(H)\le\kappa_e(H)$, and $Q_H(s)\ge1/\kappa_e(H)$ for all $s\ne0$.
\item If a connected graph $H'$ arises from $H$ by deleting edges other than $e$ and contracting edges other than $e$ and not parallel to $e$, then $\kappa_e(H')\le\kappa_e(H)$.
\item $\kappa_e(H_1\cup_eH_2)=\max\{\kappa_e(H_1),\kappa_e(H_2)\}$.
\item If $H$ is planar, then $\kappa_e(H)=1$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) If the implication holds, then $P_uP_v$ is in $L_d(H)$ a product of $N$ conjugates of elements $P_w^{\pm1}$, $w\ne u,v$, and Lemma~\ref{lem:meet}(a) gives $\kappa_e(H)\le\max(1,N)$. If it fails, the canonical trace of the group $L_d(H)/\langle\!\langle P_w:w\ne u,v\rangle\!\rangle$
has $\Prb(P_w\ne1)=0$ for $w\ne u,v$ and $\Prb(P_uP_v=1)<1$, because $P_uP_v$ is not trivial in this group.

(b) Let $\kappa=\kappa_e(H)<\infty$ and $c=\sum_{w\ne u,v}q_w$. By Lemma~\ref{lem:meet}, $\Prb(P_u\ne1)\le\Prb(P_uP_v\ne1)+\Prb(P_v\ne1)\le\kappa(c+\Prb(P_v\ne1))$, which is the first claim. Now put the whole sum $s\neq0$ at $u$. A vector fixed by $\om^{-s}P_u$ and by $P_v$ is an eigenvector of $P_uP_v$ for $\om^s\ne1$. So
$q_u+q_v\ge\Prb(P_uP_v\ne\om^s)\ge\Prb(P_uP_v=1)\ge1-\kappa c$, and $\sum_wq_w\ge c+\max(0,1-\kappa c)\ge1/\kappa$, since $\kappa\ge1$.

(c) If all contractions are done first, then all graphs in between are connected. So it suffices to consider one step. For a deleted edge $f$ extend a tracial state on $\cA(H-f)$ by $X_f=1$. Let $f=ab$ be contracted to $w$, the edges parallel to $f$ being deleted first. As $f$ is not parallel to $e$, we may assume $b\notin\{u,v\}$. For a given tracial state on $\cA(H/f)$ define $X_f$ by $P_b=1$, as in
the proof of Lemma~\ref{lem:minor}. Then $P_a=P_w$. So the products at the ends of $e$ and the sum on the right of \eqref{eq:kappae} are the same for $H$ and for $H/f$.

(d) Let $S_i,T_i$ be the products $S,T$ for $H_i$. For $H=H_1\cup_eH_2$ we have $P_uP_v=S_1S_2T_2T_1=(S_1(S_2T_2)S_1^{-1})(S_1T_1)$. The products at the vertices of $H_i$ other than $u,v$ are the same in $H_i$ and in $H$. So Lemma~\ref{lem:meet}(a) gives
$\Prb(P_uP_v\ne1)\le\kappa_e(H_1)c_1+\kappa_e(H_2)c_2$ with $c_i$ as in \eqref{eq:edgeformula}, and $\le$ follows. The other inequality is obtained by putting all edges of $H_2-e$ or of $H_1-e$ equal to $1$.

(e) Draw $H$ in the plane. In $H/e$, where the edges parallel to $e$ become loops, the word around the new vertex is, up to conjugation, $\alpha\beta$, where $x_e\alpha$ and $x_e^{-1}\beta$ are the words around $u$ and $v$. Its image in $L_d(H)$ is $ST=P_uP_v$. Lemma~\ref{lem:word} for $H/e$, mapped to $L_d(H)$, shows that $P_uP_v$
is a product of conjugates of $P_w^{-1}$, $w\ne u,v$, each used once. Apply Lemma~\ref{lem:meet}(a).
\end{proof}

\begin{remark}\label{rem:onevertex}
One-vertex unions can be reduced to unions along edges. Let $H=H_1\vee_vH_2$, let $vu$ be an edge of $H_1$ and $vw$ an edge of $H_2$, and let $\Delta$ be the triangle on $v,u,w$. Then $H^+=H_1\cup_{vu}\Delta\cup_{vw}H_2$ is $H$ together with the edge $uw$. So $Q_H(s)\ge Q_{H^+}(s)$ by Lemma~\ref{lem:minor}, and $\kappa_e(H)\le\kappa_e(H^+)$ for
$e\in E(H)$ by Theorem~\ref{thm:kappae}(c).
\end{remark}

\subsection{Split systems}
Let $R$ be a connected graph. Give every edge $f=ab$ two letters, one at each end, and let $L^\circ_d(R)$ be the group generated by the letters $x_{a,f}$, $a\in f\in E(R)$, with the relations $x_{a,f}^d=1$; letters at the same vertex commute; and $\prod_{f\ni a}x_{a,f}=1$ for every vertex $a$. There is no relation
between letters at different vertices, so $L^\circ_d(R)$ is a free product of finite abelian groups. For a tracial state on its $C^*$-algebra put $r_f=\Prb(x_{a,f}x_{b,f}\ne1)$ for $f=ab$; this does not depend on the order of the ends. Let
\begin{equation}\label{eq:split}
Q^\circ_R(s)=\min\Bigl(\Prb(x_{a,e}x_{b,e}\ne\om^s)+\sum_{f\ne e}r_f\Bigr),
\end{equation}
where the minimum is over all tracial states. It is attained: for a unitary $U$ the number $\Prb(U=1)$ is the infimum over $n$ of the traces of $\bigl|\frac1n\sum_{i<n}U^i\bigr|^2$, which are continuous in $\tau$, so $\Prb(U\ne1)$ is lower semicontinuous on the compact set of tracial states. Multiplying letters by scalars shows that $Q^\circ_R(s)$ does not depend on $e$. Let $\kappa^\circ_e(R)\in[1,\infty]$ be the least $\kappa\ge1$ with $r_e\le\kappa\sum_{f\ne e}r_f$ for all tracial states.
So in a split system the equations at the vertices hold exactly, and the two ends of an edge may disagree.

\begin{lemma}\label{lem:split}
Let $R$ be a connected graph, $e=uv$ an edge of $R$, and $s\ne0$.
\begin{enumerate}
\item $Q^\circ_R(s)\le Q_R(s)$, $\kappa_e(R)\le\kappa^\circ_e(R)$ and $Q^\circ_R(s)\ge1/\kappa^\circ_e(R)$.
\item If $R'$ is a connected minor of $R$ with at least two vertices, then $Q^\circ_R(s)\le Q^\circ_{R'}(s)$.
\item If $R$ is planar, then $\kappa^\circ_e(R)=1$ and $Q^\circ_R(s)=1$.
\item If $R$ has a planar $k$-fold cover and $ks\ne0$, then $Q^\circ_R(s)\ge\frac1k$. In particular $Q^\circ_{K_5}(s),Q^\circ_{K_{3,3}}(s)\ge\frac12$ if $2s\ne0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Let a tracial state on $\cA(R)$ be given, with $b_a=s$ for one vertex $a$ and $b_w=0$ for $w\ne a$. At every vertex $w$ choose an edge $f_w$. Let $x_{w,f}=x_f^{\varepsilon(w,f)}$ for $f\ne f_w$, and let $x_{w,f_w}$ be $x_{f_w}^{\varepsilon(w,f_w)}$ times $\om^{b_w}P_w^{-1}$.
These elements commute at $w$, have order dividing $d$, and their product is $\om^{b_w}$. For $f=wz$ the element $x_{w,f}x_{z,f}$ is a product of those of $\om^{b_w}P_w^{-1}$, $\om^{b_z}P_z^{-1}$ for which $f_w=f$ or $f_z=f$. So $\sum_fr_f\le\sum_wq_w$. After multiplication of one letter at $a$ by $\om^{-s}$ this is a tracial state as in
\eqref{eq:split}, up to the sign of $s$, and $Q^\circ_R(-s)=Q^\circ_R(s)$ by $x\mapsto x^{-1}$.
For the second claim use the same letters at $w\ne u,v$, so $\sum_{f\ne e}r_f\le\sum_{w\ne u,v}q_w$ since $f_w\ne e$. At $u$ and $v$ take $x_{u,e}=S^{-1}$, $x_{v,e}=T^{-1}$ and the original letters on the other edges. Then $r_e=\Prb(TS\ne1)=\Prb(P_uP_v\ne1)$. The third claim follows from
$\Prb(x_{u,e}x_{v,e}\ne\om^s)\ge1-r_e$, as in Theorem~\ref{thm:kappae}(b).

(b) If $f$ is deleted, put $x_{a,f}=1$ at both ends. If $f=ab$ is contracted, after the deletion of the edges parallel to $f$, define $x_{a,f}$ and $x_{b,f}$ by the equations at $a$ and at $b$. The product of all other letters at $a$ and $b$ is $1$, so $x_{a,f}x_{b,f}=1$ and $r_f=0$.

(c), (d) Let $\varphi\colon K\to R$ be a planar $k$-fold cover, and let $K_j$ be a component with multiplicity $k_j$. Subdivide every edge of $K_j$ by a new vertex and label the two halves of an edge over $f=ab$ by $x_{a,f}$ and $x_{b,f}$, oriented towards the new vertex. The word at an old vertex is $1$, and the word at a new vertex is the inverse of
$x_{a,f}x_{b,f}$ up to conjugation. So Lemma~\ref{lem:word} gives a product of conjugates of the elements $x_{a,f}x_{b,f}$, each edge $f$ used $k_j$ times, that equals $1$. If $k_js\ne0$, Lemma~\ref{lem:meet}(a) gives $1\le k_j\bigl(\Prb(x_{a,e}x_{b,e}\ne\om^s)+\sum_{f\ne e}r_f\bigr)$, as in the proof of
Proposition~\ref{prop:cover}. This proves (d), since $K_5$ and $K_{3,3}$ embed in the projective plane. For $k=1$ we get $Q^\circ_R(s)\ge1$, and the same product shows $r_e\le\sum_{f\ne e}r_f$, so $\kappa^\circ_e(R)=1$. All letters equal to $1$ give $Q^\circ_R(s)\le1$.
\end{proof}

\begin{theorem}\label{thm:compose}
Let $R$ be a connected graph, let $F\subset E(R)$, and for $f\in F$ let $H_f$ be a connected graph that has only the edge $f$ and its ends in common with $R$; the graphs $H_f$ are otherwise disjoint. Let $H$ be the union of $R$ and all $H_f$, from which some of the edges $f\in F$ may be deleted, and suppose that $H$ is connected. Put
$\kappa=\max(1,\max_{f\in F}\kappa_f(H_f))$. Then
\[ Q_H(s)\ge\frac{Q^\circ_R(s)}{\kappa}\quad\text{for all }s,\qquad\text{and}\qquad\kappa_e(H)\le\kappa^\circ_e(R)\,\kappa\quad\text{for every }e\in E(R)\cap E(H). \]
\end{theorem}
\begin{proof}
We may assume $\kappa<\infty$. By Lemma~\ref{lem:minor} and Theorem~\ref{thm:kappae}(c) we may assume that no edge is deleted. Let a tracial state on $\cA(H)$ be given. For $f=ab\in F$, oriented from $a$ to $b$, let $T_a,T_b$ be the products of the edges of $H_f-f$ at $a$ and $b$, and put
\[ y_{a,f}=x_fT_a,\qquad y_{b,f}=x_f^{-1}T_b . \]
For the other edges of $R$ let $y_{a,f},y_{b,f}$ be $x_f,x_f^{-1}$. The $y_{a,f}$ at a vertex $a$ of $R$ commute, their orders divide $d$, and their product is $P_a$. Moreover $y_{a,f}y_{b,f}=T_aT_b$. Let $c_f$ be the sum of $q_w$ over the vertices $w$ of $H_f$ that are not ends of $f$. By \eqref{eq:kappae} for $H_f$,
$\Prb(y_{a,f}y_{b,f}\ne1)\le\kappa c_f$; for $f\notin F$ this holds with $c_f=0$.

Put the sum $s$ at a vertex of $R$. As in the proof of Lemma~\ref{lem:split}(a), multiply one letter at every vertex $a$ of $R$ by $\om^{b_a}P_a^{-1}$. This gives a split system for $R$ with sum $s$ and
\[ Q^\circ_R(s)\le\sum_{f\in F}\kappa c_f+\sum_{a\in V(R)}q_a\le\kappa\sum_{w\in V(H)}q_w . \]
Now let $e=uv\in E(R)$. Correct the letters at all $a\in V(R)\setminus\{u,v\}$ as before, and at $u$ and $v$ replace $y_{u,e},y_{v,e}$ by the inverses $S^{-1},T^{-1}$ of the products of the other letters. Then $\sum_{f\ne e}r_f\le\sum_{f\in F\setminus\{e\}}\kappa c_f+\sum_{a\in V(R)\setminus\{u,v\}}q_a$, and
$P_uP_v=S\,y_{u,e}y_{v,e}\,T$. So
\[ \Prb(P_uP_v\ne1)\le\Prb(TS\ne1)+\Prb(y_{u,e}y_{v,e}\ne1)\le\kappa^\circ_e(R)\sum_{f\ne e}r_f+\kappa c_e, \]
with $c_e=0$ if $e\notin F$. This is at most $\kappa^\circ_e(R)\,\kappa\sum_{w\ne u,v}q_w$.
\end{proof}

\begin{corollary}\label{cor:planar2sum}
Let $H_1$ be connected and let $H_2$ be connected and planar, and let $H$ be $H_1\cup_eH_2$, or the 2-sum if $H_2-e$ is connected. Then $Q^\circ_H(s)=Q^\circ_{H_1}(s)$ and
\begin{equation}\label{eq:sandwich}
Q^\circ_{H_1}(s)\le Q_H(s)\le Q_{H_1}(s).
\end{equation}
So planar unions along edges and planar 2-sums do not change $Q$ if $Q^\circ_{H_1}(s)=Q_{H_1}(s)$. If $Q_H(s)<Q_{H_1}(s)$ for some such $H$, then $0<Q_H(s)<1$.
\end{corollary}
\begin{proof}
The graph $H_1$ is a minor of $H$, as in the proof of Theorem~\ref{thm:rigid}(d). So $Q_H\le Q_{H_1}$ and $Q^\circ_H\le Q^\circ_{H_1}$ by Lemmas~\ref{lem:minor} and~\ref{lem:split}(b). Theorem~\ref{thm:compose} with $R=H_1$ and $\kappa=\kappa_e(H_2)=1$ gives $Q_H\ge Q^\circ_{H_1}$.
For a split system on $H$ put, in the same way, $y_{u,e}=x_{u,e}T_u$ and $y_{v,e}=T_vx_{v,e}$, where $T_u,T_v$ are the products of the letters of $H_2-e$ at $u$ and $v$. Replacing $x_{u,e},x_{v,e}$ in $H_2$ by $T_u^{-1},T_v^{-1}$ we get from $\kappa^\circ_e(H_2)=1$ that $\Prb(T_uT_v\ne1)$ is at most the sum of the $r_f$ over $E(H_2)\setminus\{e\}$. So
$\Prb(y_{u,e}y_{v,e}\ne1)$ is at most this sum plus $r_e$, and $Q^\circ_{H_1}\le Q^\circ_H$ for the union, if the sum $s$ is placed at $e$. The 2-sum is a minor of the union, so its $Q^\circ$ is at least as large by Lemma~\ref{lem:split}(b).
Finally, $n_d(H)=n_d(H_1)$ by Theorem~\ref{thm:rigid}(b),(d), so $Q_H(s)=0$ if and only if $Q_{H_1}(s)=0$ by Lemma~\ref{lem:perfect}, and $Q_{H_1}(s)\le1$.
\end{proof}

\subsection{One crossing}
Let $R$ be a connected graph with a drawing in the plane that has exactly one crossing, and let the crossing edges be $e=ac$ and $f=bd$ with four different ends. For a split system on $R$ put
\[ A=x_{a,e},\quad A'=x_{c,e}^{-1},\quad B=x_{b,f},\quad B'=x_{d,f}^{-1},\qquad \rho=\sum_{g\ne e,f}r_g . \]
So $r_e=\Prb(A\ne A')$ and $r_f=\Prb(B\ne B')$; here $\Prb(X\ne Y)$ means $\Prb(XY^{-1}\ne1)$.

\begin{lemma}\label{lem:crossing}
$\Prb(AB=B'A')\ge1-\rho$ and $\Prb(BA=A'B')\ge1-\rho$.
\end{lemma}
\begin{proof}
We may assume that the ends occur around the crossing in the clockwise order $a,b,c,d$. Replace the crossing by a new vertex $x$ and subdivide every edge $g\ne e,f$ as in the proof of Lemma~\ref{lem:split}(c). The result is a connected plane graph, in which the edges $xa,xb,xc,xd$ have the letters $x_{a,e},x_{b,f},x_{c,e},x_{d,f}$. The word at $x$ is $W=A^{-1}B^{-1}A'B'$. By Lemma~\ref{lem:word} $W$ is a product of conjugates of the $(x_{p,g}x_{q,g})^{-1}$, $g=pq\ne e,f$, each used once. So $\Prb(W\ne1)\le\rho$, and $W=1$ means $BA=A'B'$. The reflected drawing gives the word $A^{-1}B'A'B^{-1}$, that is $AB=B'A'$.
\end{proof}

\begin{theorem}\label{thm:onecrossing}
Let $d$ be odd and $R,e,f$ as above. Then $\kappa_e(R)\le\kappa^\circ_e(R)\le d$. In particular $\kappa^\circ_e(R)\le d$ for every edge $e$ of $K_5$ and of $K_{3,3}$.
\end{theorem}
\begin{proof}
Let $\sigma=\rho+r_f=\sum_{g\ne e}r_g$. From $A'^{-1}B^{-1}AB=(A'^{-1}B^{-1}B'A')(A'^{-1}B'^{-1}AB)$ and Lemma~\ref{lem:crossing} we get $\Prb(A'=B^{-1}AB)\ge1-\sigma$. In the same way $\Prb(A'=BAB^{-1})\ge1-\sigma$. Hence $\Prb(B^2AB^{-2}=A)\ge1-2\sigma$. Let $d=2k+1$. The element $B^{2k}AB^{-2k}A^{-1}$ is a product of
$k$ conjugates of $B^2AB^{-2}A^{-1}$, and $B^{2k}=B^{-1}$. So $\Prb(B^{-1}AB=A)\ge1-2k\sigma$, and $\Prb(A'=A)\ge1-(2k+1)\sigma$. This is $r_e\le d\sigma$. The first inequality is Lemma~\ref{lem:split}(a).

The graphs $K_5$ and $K_{3,3}$ have drawings with one crossing; the crossing edges are disjoint, and every edge can be moved to $e$ by an automorphism.
\end{proof}
For other graphs with one crossing the theorem says something only about the two crossing edges, and it does not extend to the other edges.

\begin{corollary}\label{cor:V8rim}
Let $d$ be odd, and let $V_8$ be the cycle of length $8$ together with its four long diagonals. Then $\kappa_e(V_8)\le d$ for all edges $e$ of the cycle. In particular $V_8$ is rigid at every vertex.
\end{corollary}
\begin{proof}
Let $a_1,a_2,a_3,a_4,b_1,b_2,b_3,b_4$ be the vertices in the order of the cycle. The diagonals are $a_ib_i$. Draw the ladder with the rails $a_1a_2a_3a_4$ and $b_1b_2b_3b_4$ and the rungs $a_ib_i$ in the plane. The remaining edges $a_4b_1$ and $b_4a_1$ can be added with one crossing. Since the rotations of the cycle are automorphisms,
Theorem~\ref{thm:onecrossing} applies to all edges of the cycle. Every vertex lies on such an edge; use Theorem~\ref{thm:kappae}(b) and Theorem~\ref{thm:glue}(b).
\end{proof}
We shall see in Section~\ref{sec:proj} that $\kappa_e(V_8)=\infty$ for the diagonals.

\subsection{Graphs without a \texorpdfstring{$K_{3,3}$}{K33} minor}
Let $H$ be a simple connected graph with at least three vertices. The blocks of $H$ are single edges or arise by 2-sums from their 3-connected components. Keep the edges that are deleted in these 2-sums, and join the blocks by triangles as in Remark~\ref{rem:onevertex}, applied repeatedly. The result is a graph $H^+$ on the same vertices that contains $H$
and arises from parts by unions along edges, without deletions. The parts are the 3-connected components of the blocks, triangles, and possibly single edges and bundles of parallel edges. We use a bundle whenever several parts are glued along the same edge, so every gluing edge belongs to exactly two parts. The parts form a tree $\mathcal T$: two parts are joined if they are glued along an edge.

The graph $H^+$ and the tree $\mathcal T$ depend on the edges at the cut vertices that are used for the triangles. Let $D(H)$ be the least number $D$ such that, for some choice of them, every path in $\mathcal T$ contains at most $D$ nonplanar parts. In the following proof we fix such a choice. Clearly $D(H)$ is at most the number of nonplanar 3-connected components of $H$. For a graph with parallel edges we define $D(H)$ by the underlying simple graph, and $D(H)=0$ if $H$ has two vertices.

\begin{theorem}\label{thm:quant}
Let $d$ be odd, let $H$ be a connected graph with $m\geq2$ vertices all of whose nonplanar 3-connected components are $K_5$ or $K_{3,3}$, for example a graph without a $K_{3,3}$ minor, and let $D=D(H)$. Then for $\sum_vb_v=s\ne0$
\[ Q_H(s)\ge\beta_D:=\begin{cases}d^{-D/2}&\text{if $D$ is even},\\[2pt]\frac12d^{-(D-1)/2}&\text{if $D$ is odd},\end{cases}\qquad\text{so}\qquad1-\frac1m\le\nutr(H,b)\le1-\frac{\beta_D}m .\]
Moreover $\kappa_e(H)\le d^D$ for every edge $e$ of $H$.
\end{theorem}
\begin{proof}
A graph without a $K_{3,3}$ minor belongs to the class by \cite{Wagner1937,Hall1943}. By Lemma~\ref{lem:simple} and its proof we may assume that $H$ is simple: if parallel edges are replaced by their product, the products $P_w$ do not change. For $m=2$ the graph is planar. Let $H^+$ and $\mathcal T$ be as in the definition of $D(H)$. By Lemma~\ref{lem:minor} and Theorem~\ref{thm:kappae}(c) it suffices to prove the bounds for $H^+$. Remove an edge of $\mathcal T$, or none, and let $e$ be the corresponding gluing edge, or any edge of $H^+$. Consider the union of the parts in one component of the remaining forest that has a part $R$ containing $e$, and take $R$ as its root. Let $H_f$ be the unions of the parts
beyond the gluing edges $f$ of $R$ in this component. Theorem~\ref{thm:compose} gives $\kappa_e\le\kappa^\circ_e(R)\max(1,\max_f\kappa_f(H_f))$ for the union of the subtree, where $\kappa^\circ_e(R)=1$ for planar $R$ by Lemma~\ref{lem:split}(c), and $\kappa^\circ_e(R)\le d$ for $R=K_5,K_{3,3}$ by Theorem~\ref{thm:onecrossing}. By induction $\kappa_e\le d^j$, where
$j$ is the largest number of nonplanar parts on a path that starts at the root of the subtree. If no edge of $\mathcal T$ is removed, then $j\le D$, and this proves the last claim.

Choose a path in $\mathcal T$ with $D$ nonplanar parts $N_1,\dots,N_D$ in this order. If $D=0$, then $H^+$ is planar. If $D>0$ is even, cut $\mathcal T$ at an edge of the path between $N_{D/2}$ and $N_{D/2+1}$. This writes $H^+$ as a union $H'\cup_eH''$. Paths that start at the cut contain at most $D/2$ nonplanar parts on each
side, since otherwise there would be a path with more than $D$ of them. So $\kappa_e(H'),\kappa_e(H'')\le d^{D/2}$, and $Q_{H^+}(s)\ge d^{-D/2}$ by Theorem~\ref{thm:kappae}(b),(d). If $D$ is odd, take $N=N_{(D+1)/2}$ as the root. Paths that start at a neighbour of $N$ and do not return to $N$ contain at most $(D-1)/2$ nonplanar parts. Theorem~\ref{thm:compose}
with $R=N$ and Lemma~\ref{lem:split}(d) give $Q_{H^+}(s)\ge\frac12d^{-(D-1)/2}$; here $2s\ne0$ since $d$ is odd.
\end{proof}
For $D=1$ this is the bound $Q_H(s)\ge\frac12$, which also follows from Proposition~\ref{prop:cover}(b), because these graphs embed in the projective plane. The new cases are those with $D\ge2$. If $3\mid d$, $3\nmid s$ and all nonplanar blocks are of type $K_{3,3}$ or $K_5$, then Theorem~\ref{thm:C} and Proposition~\ref{prop:several} give better bounds.

\subsection{A finite inequality}
Let now $d=3$. The following statement reduces the expected value $1-\frac1m$ for all graphs without a $K_{3,3}$ minor to one inequality for the graph $K_5$.

\begin{theorem}\label{thm:reduction}
Let $d=3$ and let $e$ be an edge of $K_5$.
\begin{enumerate}
\item If $Q^\circ_{K_5}(1)=1$, then $\nutr(H,b)=1-\frac1m$ for every connected graph $H$ with $m$ vertices of which exactly one 3-connected component is nonplanar, and this is $K_5$, and all $b$ with $\sum_vb_v\ne0$.
\item If $\kappa^\circ_e(K_5)=1$, that is, if
\begin{equation}\label{eq:polygon}
r_e\le\sum_{f\ne e}r_f\qquad\text{for all split systems on $K_5$,}
\end{equation}
then $\kappa_g(H)=1$ for all edges $g$ and $\nutr(H,b)=1-\frac1m$ for every connected graph $H$ with $m\ge2$ vertices without a $K_{3,3}$ minor and all $b$ with $\sum_vb_v\ne0$.
\item If \eqref{eq:polygon} holds for $K_5$ and for $K_{3,3}$, then the conclusion of \textup{(b)} holds for all connected graphs whose nonplanar 3-connected components are $K_5$ or $K_{3,3}$.
\end{enumerate}
\end{theorem}
\begin{proof}
In (a) use Theorem~\ref{thm:compose} with $R=K_5$ and planar $H_f$, for which $\kappa_f(H_f)=1$. In (b) and (c) the induction in the proof of Theorem~\ref{thm:quant} gives $\kappa_g(H)=1$ for all $g$, and $Q_H(s)\ge1$ by Theorem~\ref{thm:kappae}(b).
\end{proof}

\section{Graphs in the projective plane}\label{sec:proj}

By Theorem~\ref{thm:rigid}(b),(c) many graphs are strongly rigid for odd $d$, and one could expect this for all connected graphs that embed in the projective plane, since they have $n_d=1$ (Proposition~\ref{prop:known}(b)). We show that
the Wagner graph is a counterexample, and that rigidity at every vertex nevertheless holds for a large class of such graphs. Graphs that do not embed in the projective plane are the subject of Section~\ref{sec:k3n}.
The terms \emph{satisfied} and \emph{free} are those of Section~\ref{sec:rigid}.

\subsection{The Wagner graph}
Let $V_8$ be the Wagner graph (the M\"obius ladder with four rungs): it has the rim edges $r_i=(i\to i+1)$, $i\in\Z_8$, and the chords $c_i=(i\to i+4)$, $0\le i\le3$. We use the same letters for the group elements. The graph
embeds in the projective plane: the rim bounds a disc, and the chords pass through the complementary M\"obius strip.

\begin{theorem}\label{thm:V8}
Let $d>1$ be odd. Then $V_8$ is not strongly rigid. More precisely, over a finite field of characteristic $2$ there are invertible $3\times3$ matrices that satisfy
the relations of $L_d(V_8)$ and $P_w=1$ for all $w\ne0,4$, while $P_0P_4=1+E_{13}\ne1$.
\end{theorem}
\begin{proof}
Let $F$ be a finite field of characteristic $2$ with an element $z$ of multiplicative order $d$, and let $y=(1+z)^{-1}$. Put $c_0=1$ and
\[
r_0=\begin{pmatrix}z&0&0\\0&1&0\\0&0&1\end{pmatrix},\
r_1=\begin{pmatrix}z&0&0\\0&z&0\\0&0&1\end{pmatrix},\
r_2=\begin{pmatrix}z&1&0\\0&1&0\\0&0&1\end{pmatrix},\
r_3=\begin{pmatrix}z&0&y\\0&z&1\\0&0&1\end{pmatrix},
\]
\[
r_4=\begin{pmatrix}z^{-1}&0&yz^{-1}\\0&1&0\\0&0&1\end{pmatrix},\
r_5=\begin{pmatrix}z^{-1}&0&yz^{-1}\\0&z^{-1}&0\\0&0&1\end{pmatrix},\
r_6=\begin{pmatrix}z^{-1}&z^{-1}&yz^{-1}\\0&1&0\\0&0&1\end{pmatrix},
\]
\[
r_7=\begin{pmatrix}z^{-1}&0&0\\0&z^{-1}&z^{-1}\\0&0&1\end{pmatrix},\
c_1=\begin{pmatrix}1&0&0\\0&z^{-1}&0\\0&0&1\end{pmatrix},\
c_2=\begin{pmatrix}1&1&0\\0&z&0\\0&0&1\end{pmatrix},\
c_3=\begin{pmatrix}1&z^{-1}&yz^{-1}\\0&z^{-1}&z^{-1}\\0&0&1\end{pmatrix}.
\]
Each of these matrices $x\ne1$ satisfies $(x-1)(x-\lambda)=0$ with $\lambda=z$ or $\lambda=z^{-1}$. As $\lambda\ne1$, it is diagonalizable with eigenvalues in $\langle z\rangle$, so $x^d=1$. Direct
multiplication, using $y(1+z)=1$ and $2=0$, shows that $r_i$ commutes with $r_{i+1}$ for all $i\in\Z_8$ and that
\[ r_{i-1}r_i^{-1}=c_i=r_{i+4}r_{i+3}^{-1}\qquad(i=1,2,3). \]
These are the relations $P_i=1$ and $P_{i+4}=1$. At a satisfied vertex the element of the chord is thus a word in the two rim elements, and these commute; at the vertices $0$ and $4$ the chord is $1$. So all relations of $L_d(V_8)$ hold. Finally
$P_0P_4=r_0r_7^{-1}\,r_4r_3^{-1}=1+E_{13}$.
\end{proof}
By Theorem~\ref{thm:rigid}(a) no connected graph with a $V_8$ minor is strongly rigid for odd $d>1$. An example is the Petersen graph: delete an edge and suppress the two vertices of degree $2$.

\begin{lemma}\label{lem:W7}
The graph $V_8/r_0$ is strongly rigid for every odd $d$.
\end{lemma}
\begin{proof}
Let $w$ be the new vertex; its edges are $r_1,r_7,c_0,c_1$. By Theorem~\ref{thm:kappae}(a) we have to show $\kappa_f(V_8/r_0)<\infty$ for every edge $f$. If $f$ is a rim edge of $V_8$, use Theorem~\ref{thm:kappae}(c) and Corollary~\ref{cor:V8rim}. For $f=c_2$ and $f=c_3$ draw the cycle $r_1r_2\cdots r_7$ as a circle, $c_2$ and $c_3$ inside, and $c_0$ and $c_1$ outside. The only crossing is that of $c_2=26$ with $c_3=37$, and Theorem~\ref{thm:onecrossing} applies.
The reflection $i\mapsto1-i$ of $V_8$ exchanges $0$ and $1$, and up to orientation it exchanges $c_0$ and $c_1$. So only the case $f=c_0$ remains, in which $w$ and $4$ are free.

Put $A=r_2$, $B=r_6$, $C=c_2$, $D=c_3$. At the vertices $2,3,6,7$ we see that $A,B$ commute with $C,D$. The satisfied vertices give $r_1=CA$, $r_7=BD$, $r_3=D^{-1}A$, $r_5=C^{-1}B$, and
$r_4=c_1^{-1}r_5$. From $[r_1,r_7]=1$ we get $CD\cdot AB=DC\cdot BA$. So $\zeta:=(DC)^{-1}CD=BA(AB)^{-1}$ commutes with $A,B,C,D$, and
$CD=\zeta DC$, $BA=\zeta AB$, $\zeta^d=1$. Then
\[ r_3r_5r_3^{-1}=D^{-1}C^{-1}D\cdot ABA^{-1}=\zeta^{-1}C^{-1}\cdot\zeta^{-1}B=\zeta^{-2}r_5 . \]
The element $c_1$ commutes with $r_1,r_5,r_7$ (edges at $w$ and at $5$). Hence it commutes with $r_1r_5=AB$, $r_5r_1=BA$ and $r_7r_5^{-1}=DC$, so with $\zeta$ and
with $r_3=D^{-1}C^{-1}\cdot CA=\zeta^{-1}(DC)^{-1}r_1$. Since $r_3$ also commutes with $r_4=c_1^{-1}r_5$, it commutes with $r_5$. So $\zeta^2=1$, and
$\zeta=1$ because $d$ is odd. Now $A,B,C,D$ commute and
\[ P_wP_4=r_1c_1r_7^{-1}\,r_4r_3^{-1}=r_1r_7^{-1}r_5r_3^{-1}=CA\,D^{-1}B^{-1}\,C^{-1}B\,A^{-1}D=1 .\qedhere \]
\end{proof}

\begin{theorem}\label{thm:V8min}
For every odd $d>1$ the graph $V_8$ is minor-minimal among the connected graphs with at least two vertices that are not strongly rigid.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:rigid}(a) it suffices to delete or to contract one edge. Up to symmetry there are four cases. Deleting a rim edge gives a subdivision of the triangular prism, which is planar, and deleting a chord gives
a subdivision of $K_{3,3}$; contracting a chord gives a planar graph; contracting a rim edge gives the graph of Lemma~\ref{lem:W7}. A subdivision has the same 3-connected components, up to cycles and bundles of parallel edges. So the first three graphs are strongly rigid by Theorem~\ref{thm:rigid}(a),(b).
\end{proof}

\begin{proposition}[computer-assisted]\label{prop:twelve}
Let $d=3$ or $d=5$. Then $V_8$ is the only simple 3-connected graph with at most $12$ edges that is not strongly rigid. Every connected graph with at least two vertices and at most $11$ edges is strongly rigid.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:rigid}(a),(b) the first statement implies the second, and only nonplanar graphs matter. A simple 3-connected graph with $n$ vertices and at most $12$ edges has $3n\le24$. For $n\le7$ we went through the list of all graphs with at most seven vertices, and for $n=8$ the graph is
cubic. There are $1,2,3,10$ nonplanar 3-connected graphs with $9,10,11,12$ edges. For one edge $uv$ of every orbit of the automorphism group a partial coset enumeration over the trivial subgroup derived $P_uP_v=1$ from the presentation, except
for the chords of $V_8$, where Theorem~\ref{thm:V8} applies.
\end{proof}
An identity found by a partial coset enumeration is a consequence of the relations, whether or not the enumeration ends. The list of graphs and the derivations were obtained by two independent pairs of programs; the other pair used the splitter theorem and Knuth--Bendix completion.
For $d=5$ the second pair treated only the graphs with at most $11$ edges, so for the graphs with $12$ edges and $d=5$ we rely on the coset enumeration alone.

\subsection{Curves that meet the graph in few vertices}
A \emph{noose} of a graph $H$ drawn in the projective plane is a simple closed noncontractible curve that meets $H$ only in vertices.

\begin{lemma}\label{lem:disc}
Let $G$ be a graph drawn in a closed disc, let $y_1,\dots,y_k$ be its vertices on the boundary, in counterclockwise order, and let every component of $G$ contain
some $y_i$. Let elements $x_e$ of a group be given such that the edges at every interior vertex commute. Let $W_i$ be the signed product
of the edges at $y_i$, read clockwise around $y_i$ from boundary to boundary, and let $\overline W_i$ be the product of the same letters in the opposite order. Then each of
$W_1W_2\cdots W_k$ and $\overline W_k\cdots\overline W_2\overline W_1$ is a product of conjugates of the elements $P_x^{-1}$, $x$ an interior vertex, each $x$ used once. In particular, both are $1$ if $P_x=1$ for all interior $x$.
\end{lemma}
\begin{proof}
Let $f$ join $y_i$ to an interior vertex $x$. The letter of $f$ in $W_i$ equals the word of the other letters at $x$, read clockwise and starting just after $f$, times a conjugate of $P_x^{-1}$. Replacing the letter by this word is the contraction of $f$, and it changes $W_1\cdots W_k$ only by
a factor that is a conjugate of $P_x^{-1}$. In this way all interior vertices are absorbed. Now
all edges are chords or loops without crossings in the disc, and in the cyclic word every edge gives two inverse letters. An innermost edge gives two adjacent
inverse letters; cancel them and repeat. The second statement is the first one for the reflected drawing, since the letters at an interior vertex commute.
\end{proof}

\begin{theorem}\label{thm:width}
Let $d$ be odd and let $H$ be a connected graph drawn in the projective plane. If some noose passes through $v$ and through at most one other vertex, then $H$
is rigid at $v$. More precisely,
\[ \Prb(P_v\ne1)\le 2d\sum_{x\ne v}\Prb(P_x\ne1) \]
for every tracial state on $\cA(H)$, that is, $\kappa_v(H)\le2d$.
\end{theorem}
\begin{proof}
Let the noose pass through $v$ and $w$, let all vertices except $v$ be satisfied, and put $p=P_v$. Cut the plane along the noose. The result is a disc whose boundary
contains two copies of $v$ and two copies of $w$, in the cyclic order $v,w,v',w'$. The edges at $v$ are divided between $v$ and $v'$; let the signed products be $A$
and $A^{-1}p$. The products at $w$ and $w'$ are $B$ and $B^{-1}$. Edges at $v$ commute, and so do edges at $w$; hence these products do not depend on the direction of
reading. Lemma~\ref{lem:disc} gives
\begin{equation}\label{eq:twoeq}
A\,B\,A^{-1}p\,B^{-1}=1,\qquad B^{-1}\,A^{-1}p\,B\,A=1 .
\end{equation}
Since $p$ commutes with $A$, the first equation says $ABA^{-1}=Bp^{-1}$, and the second, conjugated by $A$, says $ABA^{-1}=pB$. So $B^{-1}pB=p^{-1}$. But $B^d=1$ and
$d$ is odd, so $p=B^{-d}pB^d=p^{-1}$. With $p^d=1$ we get $p=1$. If the noose meets $H$ only in $v$, the lemma gives $p=AA^{-1}p=1$.

For the inequality let $q=\sum_{x\ne v}\Prb(P_x\ne1)$. In general the product at $w'$ is $B^{-1}P_w$, and by Lemma~\ref{lem:disc} the left-hand sides of \eqref{eq:twoeq} are products of conjugates of
the elements $P_x^{-1}$, $x\ne v$, each used once. So $U=B^{-1}pB\,p$ is a product of conjugates of elements $P_x^{\pm1}$ in which every $x\ne v$ is used twice, and $\Prb(U\ne1)\le2q$ by Lemma~\ref{lem:meet}(a). From $B^{-1}pB=Up^{-1}$ and $B^{-d}pB^d=p$ we see that
$p^2$ is a product of $d$ conjugates of $U^{\pm1}$. So $\Prb(p^2\ne1)\le2dq$, and $p^2\xi=\xi$ is equivalent to $p\xi=\xi$ because $p^d=1$ and $d$ is odd. If the noose meets $H$ only in $v$, then $\Prb(p\ne1)\le q$ in the same way.
\end{proof}

\begin{corollary}\label{cor:class}
Let $d$ be odd and let $H$ be a connected graph drawn in the projective plane such that every vertex lies on a noose that meets $H$ in at most two vertices. Then $H$ is rigid at every
vertex, and so are all its connected minors.
\end{corollary}
\begin{proof}
Rigidity at every vertex passes to connected minors: the proof of Theorem~\ref{thm:rigid}(a) applies with one free vertex.
\end{proof}
The corollary applies to $K_{3,3}$ and to the M\"obius ladders of every length: a noose through two opposite rim vertices $i,i+n$ runs through the disc bounded by the rim and returns through a face next to the
rung between them. The ladders with at least four rungs have a $V_8$ minor, so they are not strongly rigid, and Theorem~\ref{thm:rigid} does not give their rigidity at a vertex.

\subsection{The Petersen graph and \texorpdfstring{$K_6$}{K6}}
Let $\theta=e^{\pi i/3}$ and let $\Lambda=\Z[\theta]$ be the triangular lattice. Then $\theta^{j+3}=-\theta^j$ and $\theta^j+\theta^{j+2}=\theta^{j+1}$. In this subsection the indices of $e_k,S_k,a_k,b_k$ are taken mod~$6$.

\begin{lemma}\label{lem:lattice}
Let $e_0,\dots,e_5$ be permutations of a set $X$, let $S_k=e_ke_{k-1}^{-1}$, and suppose that
\begin{equation}\label{eq:com}
[e_k,e_{k+1}]=1,\qquad [S_k,S_{k+3}]=1\qquad\text{for all }k.
\end{equation}
Let a point $o\in X$ be fixed by all $a_k=e_{k+1}^{-1}e_ke_{k-1}^{-1}$ and all $b_k=e_{k+1}e_k^{-1}e_{k-1}$. Then the group generated by the $e_k$ acts on the orbit of $o$ through the group $\Lambda$, where $e_k$ acts as $\theta^k$. In particular
$e_4^{\,n}e_2^{\,n}e_0^{\,n}$ fixes $o$ for every $n\ge1$.
\end{lemma}
\begin{proof}
Call a point \emph{good} if it is fixed by all $a_k$ and $b_k$. We write $e\cdot x$ for the action and put $v_j=e_j\cdot o$. We first show that all $v_j$ and all $e_j^{-1}\cdot o$ are good. Note that $S_k=e_{k-1}^{-1}e_k$ by \eqref{eq:com}.

\emph{(1)} From $a_k=e_{k+1}^{-1}S_k$ we get $S_k\cdot o=v_{k+1}$; from $a_{k-1}^{-1}=e_{k-2}S_k$ we get $S_k\cdot o=e_{k-2}^{-1}\cdot o$. Hence
$e_{j+3}^{-1}\cdot o=v_j$, that is, $e_{j}\cdot v_{j+3}=o$. With this, $a_j$ and $b_j^{-1}=e_{j-1}^{-1}e_je_{j+1}^{-1}$ give
\[ e_j\cdot v_{j+2}=v_{j+1},\qquad e_j\cdot v_{j-2}=v_{j-1}. \]

\emph{(2)} Put $m_j=e_je_{j+1}\cdot o$; so $e_j\cdot v_{j+1}=e_{j+1}\cdot v_j=m_j$. Put $n_j=e_j^{-1}e_{j+1}^{-1}\cdot o$; so $e_j\cdot n_j=v_{j-2}$ and
$e_{j+1}\cdot n_j=v_{j+3}$. Put $s_j=e_j\cdot v_j$ and $t_j=e_{j+3}^{-1}\cdot v_j$.

\emph{(3)} Apply $e_je_{j+1}=e_{j+1}e_j$ to $v_{j+2}$ and to $v_{j-1}$: we get $e_j\cdot m_{j+1}=s_{j+1}$ and $e_{j+1}\cdot m_{j-1}=s_j$. Apply
$e_j^{-1}e_{j+1}^{-1}=e_{j+1}^{-1}e_j^{-1}$ to the same two points: we get
$e_{j+1}^{-1}\cdot n_{j-1}=t_{j+3}$ and $e_j^{-1}\cdot n_{j+1}=t_{j+4}$.

\emph{(4)} We have $S_{k+3}\cdot v_k=e_{k+2}^{-1}e_{k+3}e_{k+3}^{-1}\cdot o=v_{k-1}$ and $S_k\cdot v_{k-1}=e_ke_{k-1}^{-1}\cdot v_{k-1}=v_k$. So $S_kS_{k+3}=S_{k+3}S_k$ fixes $v_k$.
As $S_k$ commutes with $e_k$, we have $S_k\cdot v_k=e_kS_k\cdot o=e_k\cdot v_{k+1}=m_k$, so $S_{k+3}\cdot m_k=v_k$, that is,
$e_{k+2}^{-1}\cdot m_k=e_{k+3}^{-1}\cdot v_k=t_k$. The substitution $e_j\mapsto e_{-j}^{-1}$ preserves the assumptions, since it maps $S_k,a_k,b_k$ to $S_{1-k},a_{-k}^{-1},b_{-k}^{-1}$. It maps $v_j,m_j,n_j,s_j,t_j$ to
$v_{3-j},n_{-j-1},m_{-j-1},t_{3-j},s_{3-j}$. So the last formula gives $e_{i+1}\cdot n_{i+2}=s_i$ for all $i$. By (3) also $e_{i+1}\cdot m_{i-1}=s_i$. So $n_{i+2}=m_{i-1}$, that is, $m_k=n_{k+3}$ for all $k$.

\emph{(5)} By (2), (4) and (3), $S_{j-1}\cdot v_j=e_{j-1}e_{j-2}^{-1}\cdot v_j=e_{j-1}\cdot n_{j-3}=e_{j-1}\cdot m_j=s_j$, and also
$S_{j-1}\cdot v_j=e_{j-2}^{-1}e_{j-1}\cdot v_j=e_{j-2}^{-1}\cdot m_{j-1}=e_{j-2}^{-1}\cdot n_{j-4}=t_j$. So $s_j=t_j$.

\emph{(6)} The points $c_0=s_0$, $c_1=m_0$, $c_2=v_1$, $c_3=o$, $c_4=v_5$, $c_5=m_5$ satisfy $e_i\cdot v_0=c_i=e_{i+3}^{-1}\cdot v_0$, $e_i\cdot c_{i+2}=c_{i+1}$ and
$e_i\cdot c_{i-2}=c_{i-1}$ for all $i$, where the indices of the $c_i$ are taken mod~$6$; each of these equalities is contained in (1)--(5). They imply that $v_0$ is good:
$a_k\cdot v_0=e_{k+1}^{-1}e_k\cdot c_{k+2}=e_{k+1}^{-1}\cdot c_{k+1}=v_0$ and $b_k\cdot v_0=e_{k+1}e_k^{-1}\cdot c_{k-1}=e_{k+1}\cdot c_{k-2}=v_0$, where $c_{k-2}=c_{k+4}=e_{k+1}^{-1}\cdot v_0$. The
rotation $e_j\mapsto e_{j+1}$ preserves the assumptions, so all $v_j=e_{j+3}^{-1}\cdot o$ are good.

Hence all points of the orbit of $o$ are good. By (1), applied to every such point, $e_{j+3}$ acts on the orbit as $e_j^{-1}$, and $e_je_{j+2}$ acts as $e_{j+1}$. With \eqref{eq:com} these are the defining relations of $\Lambda$ for the generators $\theta^j$. Finally,
$n(1+\theta^2+\theta^4)=0$.
\end{proof}

\begin{theorem}\label{thm:pet}
For every odd $d$ the Petersen graph is rigid at every vertex.
\end{theorem}
\begin{proof}
The Petersen graph is vertex-transitive. Let only $v$ be free, let $p=P_v$, and let $w_0,w_1,w_2$ be the neighbours of $v$. The other six vertices form a hexagon $h_0h_1\dots h_5$, where
$w_k$ is adjacent to $h_k$ and $h_{k+3}$. Let $e_k$ be the element of the edge $h_k\to h_{k+1}$. The relation at $h_k$ gives the element of the edge from $w_k$ (index mod~$3$) to $h_k$; it is
$S_k=e_ke_{k-1}^{-1}=e_{k-1}^{-1}e_k$. The relation at $w_k$ gives the element $x_k=S_kS_{k+3}=S_{k+3}S_k$ of the edge $v\to w_k$. So \eqref{eq:com} holds in the group, and $p=x_0x_1x_2$ with commuting factors.

\emph{Step 1. The elements $a_k$, $b_k$, defined as in Lemma~\ref{lem:lattice}, satisfy $a_kpa_k^{-1}=b_kpb_k^{-1}=p^{-1}$.} Since $S_{k+1}$ commutes with $x_{k+1}$ and $x_{k+1}S_{k+1}^{-1}=S_{k+4}$,
\begin{align*}
S_{k+1}pS_{k+1}^{-1}&=S_{k+1}\,x_kx_{k+2}\,S_{k+4}=S_{k+1}S_k\cdot S_{k+3}S_{k+2}\cdot S_{k+5}S_{k+4}\\
 &=e_{k+1}e_{k-1}^{-1}\cdot e_{k+3}e_{k+1}^{-1}\cdot e_{k-1}e_{k+3}^{-1},\\
S_{k+1}pS_{k+1}^{-1}&=S_{k+1}\,x_{k+2}x_k\,S_{k+4}=S_{k+1}S_{k+2}\cdot S_{k+5}S_k\cdot S_{k+3}S_{k+4}\\
 &=e_k^{-1}e_{k+2}\cdot e_{k+4}^{-1}e_k\cdot e_{k+2}^{-1}e_{k+4}.
\end{align*}
In the first formula write $S_{k+1}=e_{k+1}e_k^{-1}$ and conjugate by $e_{k+1}^{-1}$; in the second write $S_{k+1}=e_k^{-1}e_{k+1}$, conjugate by $e_k$ and replace $k+1$ by $k$:
\begin{equation}\label{eq:IJ}
\begin{aligned}
e_k^{-1}pe_k&=e_{k-1}^{-1}e_{k+3}e_{k+1}^{-1}e_{k-1}e_{k+3}^{-1}e_{k+1},\\
e_kpe_k^{-1}&=e_{k+1}e_{k+3}^{-1}e_{k-1}e_{k+1}^{-1}e_{k+3}e_{k-1}^{-1}.
\end{aligned}
\end{equation}
By \eqref{eq:IJ} both $e_k(e_{k-1}^{-1}pe_{k-1})e_k^{-1}$ and $(e_{k+1}pe_{k+1}^{-1})^{-1}$ are equal to $e_ke_{k+4}^{-1}e_{k+2}e_k^{-1}e_{k+4}e_{k+2}^{-1}$. This is
the claim for $a_k$. Likewise $e_k^{-1}(e_{k-1}pe_{k-1}^{-1})e_k$ and $(e_{k+1}^{-1}pe_{k+1})^{-1}$ are both equal to
$e_{k+2}^{-1}e_{k+4}e_k^{-1}e_{k+2}e_{k+4}^{-1}e_k$, which is the claim for $b_k$.

\emph{Step 2.} Let $X$ be the set of elements of the group, and let $\varepsilon_k=-1$ for $k\in\{2,5\}$ and $\varepsilon_k=1$ otherwise. The maps $\hat e_k\colon q\mapsto(e_kqe_k^{-1})^{\varepsilon_k}$ are permutations of $X$. Inversion commutes with conjugation, so
a word in the $\hat e_k$ acts as conjugation by the same word in the $e_k$, followed by an inversion if the number of letters $\hat e_2^{\pm1},\hat e_5^{\pm1}$ is odd. Hence \eqref{eq:com} holds for the $\hat e_k$. Among three consecutive indices mod~$6$ exactly one is $2$ or $5$. So by Step~1 the words
$a_k,b_k$ in the $\hat e_k$ fix the point $p$. By Lemma~\ref{lem:lattice}, $\hat e_4^{\,d}\hat e_2^{\,d}\hat e_0^{\,d}$ fixes $p$. But $e_k^d=1$ and $d$ is odd, so $\hat e_0^{\,d}$ and $\hat e_4^{\,d}$ are the identity, and $\hat e_2^{\,d}$ is the inversion. Thus $p=p^{-1}$, and $p=1$ because $p^d=1$.
\end{proof}

\begin{lemma}\label{lem:DY}
Let $H$ contain a triangle $abc$, and let $H'$ arise from $H$ by deleting its edges and adding a vertex $y$ adjacent to $a,b,c$. If $H'$ is connected and rigid at a vertex
$v\ne y$, then $H$ is rigid at $v$.
\end{lemma}
\begin{proof}
Let elements for $H$ be given that satisfy the relations of $L_d(H)$ and $P_w=1$ for $w\ne v$. Let $x_{ab},x_{bc},x_{ca}$ be the elements of the oriented edges $a\to b\to c\to a$. Any two of them share a vertex, so they commute. Put $y_a=x_{ab}x_{ca}^{-1}$,
$y_b=x_{bc}x_{ab}^{-1}$, $y_c=x_{ca}x_{bc}^{-1}$ on the edges from $a,b,c$ to $y$. These elements have order dividing $d$, commute with the other edges at $a,b,c$ respectively and
with each other, and $y_ay_by_c=1$. So the relations of $L_d(H')$ hold, the products at the old vertices do not change, and $P_y=1$.
\end{proof}

\begin{corollary}\label{cor:K6}
For every odd $d$ the graphs $K_6$ and $K_{1,3,3}$ are rigid at every vertex, and so are all their connected minors, for example $K_{3,4}$.
\end{corollary}
\begin{proof}
In $K_6$ replace the triangles $123$, $145$, $246$, $356$ by stars, one after another; no two of them share an edge. The result has the ten vertices $1,\dots,6,y_1,\dots,y_4$ and $15$ edges; three
edges $16$, $25$, $34$ of $K_6$ remain. It is cubic and has no cycle of length at most $4$, so it is the Petersen graph. For $K_{1,3,3}$ with parts $\{z\},\{a_i\},\{b_i\}$ replace $za_1b_1$,
$za_2b_2$, $za_3b_3$; the result is cubic with ten vertices, $15$ edges and no cycle of length at most $4$. The old vertices are kept in every step, so Lemma~\ref{lem:DY} applies.
For minors argue as in Corollary~\ref{cor:class}.
\end{proof}
The Petersen graph has a $V_8$ minor, so it is rigid at every vertex but not strongly rigid.

\begin{corollary}\label{cor:sums}
Let $d$ be odd. The class $\mathcal R_d$ of connected graphs that are rigid at every vertex is closed under connected minors and under one-vertex unions. It contains all strongly rigid
graphs, the graphs of Corollary~\ref{cor:class}, $K_6$, $K_{1,3,3}$ and the Petersen graph. For every $H\in\mathcal R_d$ we have $n_d(H)=1$, and $\nutr(H,b)<1$ whenever $\sum_vb_v\ne0$.
\end{corollary}
\begin{proof}
For minors see the proof of Corollary~\ref{cor:class}. Let $H=H_1\vee_vH_2$ with $H_1,H_2\in\mathcal R_d$ and let only $u\in V(H_1)$ be free. If $u\neq v$, then rigidity of $H_2$ at $v$ shows that the product of the edges of $H_2$ at $v$ is $1$. So the product of the edges of $H_1$ at
$v$ is $1$, and $P_u=1$ by rigidity of $H_1$ at $u$. If $u=v$, both partial products are $1$. The last statement follows from the remark after Definition~\ref{def:rigid} and Lemma~\ref{lem:perfect}.
\end{proof}
For a graph in the projective plane and odd $d$ the equality $n_d(H)=1$ is known (Proposition~\ref{prop:known}(b)). Rigidity at a vertex is what is needed for one-vertex unions: such a union of two nonplanar graphs, for example of two Petersen graphs, does not embed in the projective plane.

\subsection{Nilpotent groups of small class}
The perfect solutions of Section~\ref{sec:k3n} generate finite $p$-groups. The following theorem shows that such a group cannot have small class.

\begin{theorem}\label{thm:nilpotent}
Let $H$ be a connected graph, let $G$ be a nilpotent group generated by elements $x_e$, $e\in E(H)$, that satisfy the relations of $L_d(H)$, and let $p$ be a prime such that the Sylow $p$-subgroup of $G$ has class less than $p$.
\begin{enumerate}
\item Let $d$ be a power of $p$. If $P_w=1$ in $G$ for all $w\ne u,v$, then $P_uP_v=1$. If $P_w=1$ for all $w\neq v$, then $P_v=1$.
\item If $p$ divides the order of $\om^s$, then $\sum_v\Prb(P_v\ne\om^{b_v})\ge1$ for every tracial state of the group algebra of $G$ and every $b$ with sum $s$.
\end{enumerate}
\end{theorem}
\begin{proof}
A nilpotent group that is generated by finitely many elements of finite order is finite and the direct product of its Sylow subgroups. First let $G$ be a $p$-group of class less than $p$.
By the Lazard correspondence~\cite{Lazard1954}, \cite[Ch.~10]{Khukhro1998} the set $G$ carries the structure of a Lie ring such that $xy=x+y$ if $x$ and $y$ commute, $x^{-1}=-x$, subgroups are Lie subrings, and homomorphisms between such groups are homomorphisms of Lie rings. The letters at a vertex commute, so
$P_v=\sum_{e\ni v}\pm x_e$ in the additive group. Every edge has opposite signs at its two ends, hence $\sum_vP_v=0$. This gives (a): the only summands left are $P_u$ and $P_v$, or $P_v$ alone, and $P_u=-P_v=P_v^{-1}$.

(b) We show that in a unitary representation of $G$ the equations $P_v\xi=\om^{b_v}\xi$ for all $v$ imply $\xi=0$. As in Lemma~\ref{lem:meet}, this gives the claim.
Write $d=p^am'$ with $p\nmid m'$ and choose $j$ with $j\equiv1$ modulo $p^a$ and $j\equiv0$ modulo $m'$. Replace $x_e$ by $x_e^j$. Then $P_v$ is replaced by $P_v^j$ and $\om^{b_v}$ by $\om^{jb_v}$, and $\om^{js}\ne1$, because $p$ divides the order of $\om^s$. The new letters lie in the Sylow
$p$-subgroup. So we may assume that $G$ is a finite $p$-group of class less than $p$.
Let $\xi\ne0$ satisfy $P_v\xi=\om^{b_v}\xi$ for all $v$, and let $K$ be the subgroup generated by all $P_v$. Then $K$ acts on $\xi$ by a character $\chi$. Its image is a finite cyclic $p$-group, in which the Lie ring addition is the multiplication. So $\chi$ is additive on the Lie ring $K$, and
$\om^s=\prod_v\chi(P_v)=\chi\bigl(\sum_vP_v\bigr)=1$, a contradiction.
\end{proof}
In particular Heisenberg groups modulo an odd prime $p$, of any rank, never give $Q<1$ for $d=p$. The bound on the class cannot be omitted: for $d=p=2$ the magic square gives a group of class $2$ and $Q_{K_{3,3}}(1)=0$. The theorem says nothing about groups that are not nilpotent.

\section{Exact values for \texorpdfstring{$3\mid d$}{3 | d}}\label{sec:exact}

\subsection{The method}
Let $d=3$, let $K$ be $K_{3,3}$ or $K_5$, with $m$ vertices, and let $s\ne0$. By Lemma~\ref{lem:sd}(a) and since $Q_K$ depends only on the sum, we may take $b_{v_0}=1$ for one vertex $v_0$ and $b_v=0$ otherwise.
Put $U_v=\om^{-b_v}P_v$. Then $U_v^3=1$, and the equation at $v$ is violated with probability $q_v=\frac23(1-\Real\tau(U_v))$. So
\begin{equation}\label{eq:reform}
Q_K(s)\ge1\iff\sum_v\Real\tau(U_v)\le m-\tfrac32\quad\text{for all tracial states }\tau\text{ on }\cA(K).
\end{equation}

\emph{Symmetries.} Let $f$ be an automorphism of $K$. Then $x_e\mapsto\om^{k_e}x_{f(e)}^{\pm1}$ defines an automorphism of $\cA(K)$ for any $k_e\in\Z_3$, and for suitable signs and $k_e$ it permutes the $U_v$. For $K_{3,3}$ an automorphism that
exchanges the two sides is combined with $x_e\mapsto x_e^{-1}$, if all edges are oriented from one side to the other. The reversal of words is an antiautomorphism of $\cA(K)$ that fixes every $U_v$, since the factors of $U_v$ commute. If $\tau$ is a tracial state,
then so is its composition with any of these maps. Let $S$ be a finite group of such maps. The mean of $\tau$ over $S$ is an $S$-invariant tracial state with the same value of $\sum_v\Real\tau(U_v)$. So it suffices to prove \eqref{eq:reform} for $S$-invariant $\tau$.

\emph{Certificate.} A certificate consists of up to three \emph{parts} (called \texttt{blocks} in the data files; they have nothing to do with the blocks of a graph). A part is a list of words $u_1,\dots,u_n\in L_3(K)$, an $n\times r$ matrix $N$ over $\Z[\om]$ and a Hermitian $r\times r$ matrix $Y$ over $\mathbb Q(\om)$, such that
\begin{equation}\label{eq:cert}
\sum_v\Real\tau(U_v)+\sum_{\text{parts}}\ \sum_{i,j=1}^n(NYN^*)_{ji}\,\tau(u_i^{-1}u_j)=m-\tfrac32
\end{equation}
for every $S$-invariant tracial state $\tau$, and $Y$ is positive definite. If $Y=\sum_ty_ty_t^*$ and $z_t=\sum_j(Ny_t)_ju_j$, then the inner double sum is $\sum_t\tau(z_t^*z_t)\ge0$. So a certificate proves \eqref{eq:reform}.

The identity \eqref{eq:cert} is a finite statement. Two words that are conjugate in $L_3(K)$ have the same trace, the maps in $S$ change the trace of a word by a known power of $\om$ or not at all, and $\tau(w^{-1})=\overline{\tau(w)}$. These rules divide the words that occur into
orbits. Inside an orbit the traces are determined, up to powers of $\om$ and complex conjugation, by the trace of one representative. So \eqref{eq:cert} holds if, for each orbit, the coefficients of the representative on the two sides agree, which is an equality in $\mathbb Q(\om)$.

\subsection{The two graphs}
\begin{proposition}\label{prop:K33}
For $d=3$ and $s\ne0$ we have $Q_{K_{3,3}}(s)=1$, that is, $\nutr(K_{3,3},b)=\frac56$ for every $b$ with sum $s$.
\end{proposition}
\begin{proof}[Proof \textup{(computer-assisted)}]
The assignment $x_e=1$ violates one equation, so $Q_{K_{3,3}}(s)\le1$. For the lower bound let $S$ be generated by the maps belonging to the $72$ automorphisms of $K_{3,3}$, the $3^{9-5}=81$ changes of phase $x_e\mapsto\om^{k_e}x_e$ that fix every $U_v$, and the reversal.
The archive contains a certificate with two parts for \eqref{eq:cert} with $m-\frac32=\frac92$. The words have at most four syllables. The words that occur in \eqref{eq:cert} and are not annihilated by the changes of phase fall into $542$ orbits. In each of them the identity holds, and both matrices $Y$ are positive definite. All this was verified in exact arithmetic, see Section~\ref{sec:verify}; the sizes of the matrices are in Table~\ref{tab:cert}.
\end{proof}

\begin{proposition}\label{prop:K5}
For $d=3$ and $s\ne0$ we have $Q_{K_5}(s)=1$, that is, $\nutr(K_5,b)=\frac45$ for every $b$ with sum $s$.
\end{proposition}
\begin{proof}[Proof \textup{(computer-assisted)}]
Again $x_e=1$ gives $Q_{K_5}(s)\le1$. Let $S$ consist of the $240$ maps obtained from the $120$ permutations of the vertices, with suitable phases, and the reversal. The archive contains a certificate with one part for \eqref{eq:cert} with $m-\frac32=\frac72$.
The words have at most five syllables, and those that occur in the identity fall into $657$ orbits. In each of them the identity holds, and $Y$ is positive definite. This was verified in the same way.
\end{proof}

\subsection{A stronger inequality}\label{sec:half}
For several nonplanar blocks we need more than $Q_K(s)=1$. We use the profiles $(c,p)\in\cF(K,v)$ of Section~\ref{sec:gluing}.

\begin{proposition}\label{prop:half}
Let $d=3$, let $K$ be $K_{3,3}$ or $K_5$, with $m$ vertices, and let $v$ be a vertex of $K$. Then
\begin{equation}\label{eq:half}
p(1)+\tfrac12\,p(2)\le c\qquad\text{for every }(c,p)\in\cF(K,v).
\end{equation}
Equality holds for $x_e=1$.
\end{proposition}
\begin{proof}[Proof \textup{(computer-assisted)}]
The automorphism group of $K$ is transitive on the vertices, and a change of orientation does not change the profiles. So $\cF(K,v)$ does not depend on $v$ or on the orientation, and we may choose both.
Since $p(a)=\frac13\bigl(1+2\Real\om^{-a}\tau(P_v)\bigr)$ and $\Prb(P_w\ne1)=\frac23(1-\Real\tau(P_w))$, we have
\begin{equation}\label{eq:Lambda}
p(1)+\tfrac12p(2)-c=\tfrac23\bigl(\Lambda(\tau)-(m-\tfrac74)\bigr),\qquad \Lambda(\tau)=\sum_{w\ne v}\Real\tau(P_w)+\Real\bigl((\bar\om+\tfrac12\om)\,\tau(P_v)\bigr).
\end{equation}
Let $S$ be generated by the reversal of words and by the maps $x_{uw}\mapsto x_{f(u)f(w)}$, where $f$ is an automorphism of $K$ with $f(v)=v$ and $x_{wu}=x_{uw}^{-1}$. These maps fix $P_v$ and permute the $P_w$, $w\ne v$. Hence $\Lambda$ is invariant under $S$, and it suffices to prove
$\Lambda(\tau)\le m-\frac74$ for $S$-invariant $\tau$. The archive contains, for each of the two graphs, a certificate for
\begin{equation}\label{eq:certhalf}
\Lambda(\tau)+\sum_{\text{parts}}\ \sum_{i,j=1}^n(NYN^*)_{ji}\,\tau(u_i^{-1}u_j)=m-\tfrac74 .
\end{equation}

\emph{$K_{3,3}$.} Here $m-\frac74=\frac{17}4$ and $S$ has order $24$. The certificate has three parts with words of at most four syllables. The words that occur in \eqref{eq:certhalf} fall into $4285$ orbits.

\emph{$K_5$.} Here $m-\frac74=\frac{13}4$ and $S$ has order $48$. The certificate has one part with words of at most five syllables. The words that occur in \eqref{eq:certhalf} fall into $2895$ orbits.

In each orbit the identity holds, and all matrices $Y$ are positive definite. So the double sums are nonnegative, and $\Lambda(\tau)\le m-\frac74$. For $x_e=1$ we have $c=0$ and $p(1)=p(2)=0$.
\end{proof}
Proposition~\ref{prop:half} contains Propositions~\ref{prop:K33} and~\ref{prop:K5}: by \eqref{eq:Qprofile}, $Q_K(1)=\min(c+1-p(1))\ge1$. We keep the first two certificates because they are smaller and use the full symmetry.

\subsection{Verification}\label{sec:verify}
Each certificate was checked by two programs that use only integer arithmetic for the decisions; floating-point numbers serve only to propose a factor in step~3 below. The second programs were written without access to the source code of the first. They do the following.
\begin{enumerate}[label=\textup{\arabic*.}]
\item \emph{Words.} $L_3(K)$ is a graph product of cyclic groups of order $3$, where two generators commute if the edges have a common vertex. Words are brought to a normal form for such products. Conjugacy is only used in one direction: two words are identified if one is obtained from the other by moving syllables
from the beginning to the end. If a coincidence were missed, the check could only fail, never succeed wrongly. The program also verifies directly that the maps in $S$ preserve the commutation relations and permute the $U_v$.
\item \emph{Identity.} The coefficients of all orbits in \eqref{eq:cert} are computed as integers over a common denominator and compared.
\item \emph{Positivity.} It is checked that $Y$ is Hermitian. Writing $z=u+\om v$ with real vectors $u,v$ turns $z^*Yz$ into a real quadratic form with a rational symmetric matrix $Y'$ of order $2r$. After multiplication by a power of $2$ and subtraction of a bound for the rounding, this
matrix equals $LL^{\mathsf T}+R$, where $L$ is an explicit dyadic matrix and $R$ is strictly diagonally dominant with positive diagonal. So $Y'$ is positive definite.
\end{enumerate}

\emph{Control runs.} The second programs rejected the certificates after a change of one entry of $Y$ or of $N$ by $1$ in the last place, after one letter of a word was replaced by its inverse, and for stronger statements: $Q\ge1.001$ in \eqref{eq:cert}, and $\frac12$ replaced by $0.501$ or the bound $m-\frac74$ lowered by $\frac1{1000}$ in \eqref{eq:certhalf}.
As a test that uses neither normal forms nor orbits, the identities \eqref{eq:cert} and \eqref{eq:certhalf}, averaged over $S$, were evaluated on random noncommuting matrices that satisfy the relations; they held exactly modulo primes between $2^{24}$ and $2^{30}$.

\subsection{One nonplanar block}
\begin{proposition}\label{prop:one}
Let $3\mid d$ and $3\nmid s$. If $H$ is a connected graph with at most one nonplanar block, and this block is of type $K_{3,3}$ or $K_5$, then $Q_H(s)=1$. In particular $Q_H(s)=1$ for all connected graphs with at most five vertices.
\end{proposition}
\begin{proof}
Always $Q_H(s)\le1$, so it remains to prove $Q_H(s)\ge1$. By Lemma~\ref{lem:simple} we may assume that $H$ is simple; its blocks are then replaced by the corresponding simple graphs. If $H$ is planar, use Proposition~\ref{prop:cover}(a).

Let $K$ be the nonplanar block. By Lemma~\ref{lem:sd}(b) with $d'=3$ and Propositions~\ref{prop:K33} and~\ref{prop:K5}, $Q_{K,d}(s)\ge Q_{K,3}(s\bmod3)=1$. Corollary~\ref{cor:oneblock} gives $Q_H(s)=Q_K(s)\ge1$.
A graph all of whose blocks are planar is planar, so all cases are covered.

A nonplanar graph has a minor $K_5$ or $K_{3,3}$. A simple nonplanar graph with at most five vertices is therefore $K_5$. So $H$ is planar or equal to $K_5$ if $m\le5$.
\end{proof}

\begin{proposition}\label{prop:exist}
Let $d\ge2$ and $s\ne0$. A nonplanar connected graph with $\nutr(H,b)=1-\frac1m$ for $\sum_vb_v=s$ exists if and only if $Q_{K_{3,3}}(s)=1$ or $Q_{K_5}(s)=1$.
\end{proposition}
\begin{proof}
A nonplanar $H$ has a minor $H'\in\{K_{3,3},K_5\}$. If $Q_H(s)=1$, then $1\le Q_{H'}(s)\le1$ by Lemma~\ref{lem:minor}. The converse is trivial.
\end{proof}

\begin{remark}\label{rem:limits}
(1) Lemma~\ref{lem:minor} bounds $Q_H$ from above by $Q_{H'}$ for a minor $H'$, not from below. So Theorem~\ref{thm:C} says nothing about, for example, a proper subdivision of $K_5$, or $K_{3,3}$ with an additional edge between two nonadjacent vertices. For planar 2-sums, and so for subdivisions, a sufficient condition is given in Corollary~\ref{cor:planar2sum}.
(2) If $Q_{K_n}(s)=1$ for some $n$, then $\nutr(H,b)=1-\frac1m$ for all connected graphs $H$ with $m\le n$ vertices, by Lemmas~\ref{lem:minor} and~\ref{lem:simple}. For $d=3$ the first open case is $n=6$.
\end{remark}

\section{Several nonplanar blocks}\label{sec:several}

\subsection{Blocks that meet in one vertex}
\begin{lemma}\label{lem:arc}
Let $P,C$ be unitaries of order dividing $d$ in a von Neumann algebra $M$ with a faithful normal tracial state $\tau$, and let $g\in M$ be a projection with $Pg=Cg$. Let $I$ be a set of consecutive $d$-th roots of unity. Then $\Prb(P\in I)\le\Prb(C\in I)+\tau(1-g)$.
\end{lemma}
\begin{proof}
If $I$ is empty or contains all roots, the claim is trivial. Otherwise suppose that $\xi$ is a unit vector in the ranges of $g$, of the spectral projection of $P$ for $I$, and of that of $C$ for the complement $I'$ of $I$. Then
$\langle P\xi,\xi\rangle=\langle C\xi,\xi\rangle$ lies in the convex hulls of $I$ and of $I'$. These are disjoint, because $I$ and $I'$ are separated by a line, a contradiction. So the three projections have intersection $0$, and the sum of their traces is at most $2$.
\end{proof}

\begin{theorem}\label{thm:mixed}
Let $3\mid d$ and $3\nmid s$. Let $H$ be a connected graph with $m$ vertices, and suppose that $H=H_1\vee_u\cdots\vee_uH_k$, where the $H_i$ are connected, all contain the vertex $u$, and any two of them have only $u$ in common.
Suppose that each $H_i$ has at most one nonplanar block, and that this block is of type $K_{3,3}$ or $K_5$; both types may occur. Then
\[ Q_{H,d}(s)=1,\qquad\text{that is,}\qquad \nutr(H,b)=1-\frac1m\quad\text{whenever } \sum_vb_v=s . \]
\end{theorem}
\begin{proof}
Always $Q_{H,d}(s)\le1$. By Lemma~\ref{lem:sd}(b), $Q_{H,d}(s)\ge Q_{H,3}(s\bmod3)$, and $s\bmod 3\ne0$. So let $d=3$, and by Lemma~\ref{lem:sd}(a) let $s=1$. By Lemma~\ref{lem:simple} let $H$ be simple; then a block of type $K$ is equal to $K$. Put $b_u=1$ and $b_w=0$ for $w\ne u$.
Let $\tau$ be a tracial state on $\cA(H)$. We work in the von Neumann algebra of its GNS representation, where the trace is faithful. Write $q_w=\Prb(P_w\ne1)$ and, for a unitary $P$ with $P^3=1$,
\[ Ef(P)=\Prb(P=\om)+\tfrac12\Prb(P=\om^2),\qquad f(1)=0,\ f(\om)=1,\ f(\om^2)=\tfrac12 . \]
The function $f$ is subadditive on the cube roots of unity: $f(\om\cdot\om)=\frac12\le2$, $f(\om\cdot\om^2)=0$, and $f(\om^2\cdot\om^2)=1=\frac12+\frac12$. So $Ef(PP')\le Ef(P)+Ef(P')$ if $P$ and $P'$ commute. Moreover $Ef(P)\le\Prb(P\ne1)$, and $Ef$ is invariant under conjugation.

\emph{Step 1. Let $P_u^{(i)}$ be the product of the letters of $H_i$ at $u$, and let $c_i=\sum_{w\in V(H_i)\setminus\{u\}}q_w$. Then $Ef(P_u^{(i)})\le c_i$.} All edges of $H$ at a vertex $w\ne u$ of $H_i$ lie in $H_i$, so $P_w$ is formed in $H_i$.

Let $H_i$ be planar. By Lemma~\ref{lem:word}, $P_u^{(i)}$ is a product of conjugates of the $P_w^{-1}$, $w\in V(H_i)\setminus\{u\}$, each used once. By Lemma~\ref{lem:meet}(a), $\Prb(P_u^{(i)}\ne1)\le c_i$, and $Ef(P_u^{(i)})$ is not larger.

Let $H_i$ have a nonplanar block $K$. Then $H_i$ consists of $K$ and connected graphs $G_w$, $w\in V(K)$, where $G_w$ meets $K$ only in $w$, the $G_w$ are disjoint, and $G_w=\{w\}$ is allowed. All blocks of $G_w$ are planar, so $G_w$ is planar. For $w\in V(K)$ let $P^K_w$ and $P^G_w$ be the products of the
letters of $K$ and of $G_w$ at $w$, and let $c(G_w)$ be the sum of $q_x$ over $x\in V(G_w)\setminus\{w\}$. Let $y$ be the vertex of $K$ with $u\in V(G_y)$.

If $w\in V(K)$ and $w\ne y$, then $u\notin V(G_w)$ and $P_w=P_w^KP_w^G$. The planar case, applied to $G_w$ and its vertex $w$, gives $\Prb(P_w^G\ne1)\le c(G_w)$. Hence $\Prb(P^K_w\ne1)\le q_w+c(G_w)$. The letters of $K$ define a tracial state on $\cA(K)$. So Proposition~\ref{prop:half}, with the free vertex $y$, gives
\begin{equation}\label{eq:mixedK}
Ef(P^K_y)\le\sum_{w\in V(K)\setminus\{y\}}\bigl(q_w+c(G_w)\bigr).
\end{equation}
If $u=y$, then $P^{(i)}_u=P_y^KP_y^G$, and the planar case for $G_y$ and its vertex $y$ gives $Ef(P^{(i)}_u)\le Ef(P_y^K)+\Prb(P^G_y\ne1)\le Ef(P_y^K)+c(G_y)\le c_i$.

Let $u\ne y$. All letters of $H_i$ at $u$ belong to $G_y$. By Lemma~\ref{lem:word} for the plane graph $G_y$, a product of conjugates of $P_u^{(i)}$, of $P_y^G$ and of the $P_x$ with $x\in V(G_y)\setminus\{u,y\}$, each used once, is $1$. Since $(P_y^G)^{-1}=P^K_yP_y^{-1}$, it follows that
$P^{(i)}_u$ is a product, in some order, of one conjugate $C$ of $P^K_y$ and of conjugates of the $P_x^{-1}$, $x\in V(G_y)\setminus\{u\}$, each used once; here $x=y$ is included. Moving $C$ to the front changes the other factors only by conjugation. Let $g$ be the projection onto the vectors fixed by all these other factors. Then
$P_u^{(i)}g=Cg$ and $\tau(1-g)\le\sum_{x\in V(G_y)\setminus\{u\}}q_x$. We have $f=\frac12\mathbf 1_{\{\om\}}+\frac12\mathbf 1_{\{\om,\om^2\}}$, and both sets consist of consecutive roots of unity. So Lemma~\ref{lem:arc} gives
\[ Ef(P^{(i)}_u)\le Ef(C)+\tau(1-g)\le Ef(P_y^K)+\sum_{x\in V(G_y)\setminus\{u\}}q_x , \]
and by \eqref{eq:mixedK} the right-hand side is at most $c_i$, since every vertex of $H_i$ other than $u$ is counted once.

\emph{Step 2.} All letters at $u$ commute, so the $P^{(i)}_u$ commute, and $P_u=\prod_iP^{(i)}_u$. The sets $V(H_i)\setminus\{u\}$ are disjoint. By subadditivity and Step 1,
\[ \Prb(P_u=\om)\le Ef(P_u)\le\sum_iEf(P_u^{(i)})\le\sum_ic_i=\sum_{w\ne u}q_w . \]
Therefore $\sum_{w\ne u}\Prb(P_w\ne1)+\Prb(P_u\ne\om)\ge1$ for every $\tau$, that is, $Q_{H,3}(1)\ge1$.
\end{proof}

\begin{corollary}\label{cor:twoblocks}
Let $3\mid d$ and $3\nmid\sum_vb_v$.
\begin{enumerate}
\item If a connected graph $H$ with $m$ vertices has at most two nonplanar blocks, and each of them is of type $K_{3,3}$ or $K_5$, then $\nutr(H,b)=1-\frac1m$.
\item The same holds for any number of nonplanar blocks if they are of type $K_{3,3}$ or $K_5$ and have one common vertex.
\end{enumerate}
\end{corollary}
\begin{proof}
(a) If there are two nonplanar blocks, choose a cut vertex $u$ that separates them, that is, a cut vertex on the path between them in the block--cut-vertex tree. Let $H_1$ be the subgraph induced by $u$ and the component of $H-u$ that contains the rest of the first block, and let $H_2$ be the subgraph induced by $u$ and all
other components. Each of $H_1$, $H_2$ is connected and has exactly one nonplanar block. Apply Theorem~\ref{thm:mixed}. If there is at most one nonplanar block, apply the theorem with one part. (b) Let $u$ be the common vertex, and let the $H_i$ be the subgraphs induced by $u$ and one component of $H-u$. Two different
blocks that contain $u$ lie in different $H_i$. So Theorem~\ref{thm:mixed} applies.
\end{proof}
This is Theorem~\ref{thm:C}. For $k$ copies of $K_{3,3}$ and $l$ copies of $K_5$ with one common vertex, $k+l\ge1$, the value is $\frac{5k+4l}{5k+4l+1}$.

\begin{remark}\label{rem:sharp}
Neither the condition $3\mid d$ nor the condition $3\nmid s$ can simply be omitted. For $d=2$ and $s=1$ the values of $K_{3,3}$ and of $K_5$ are $1$. For $d=6$ and $s=3$ they are $1$ as well, by the operators of the case $d=2$. For $d=5$ the question is open.
The type of the blocks matters as well, since $\nutr(K_{4,4},b)=1$ for all $d$ and $b$ by Proposition~\ref{prop:known}(c). We do not know whether the condition that each $H_i$ has only one nonplanar block is necessary, see Remark~\ref{rem:kappa}.
\end{remark}

\subsection{Other arrangements}
\begin{proposition}\label{prop:several}
Let $3\mid d$ and $3\nmid s$, and let $H$ be a connected graph all of whose nonplanar blocks are of type $K_{3,3}$ or $K_5$.
\begin{enumerate}
\item If $d=3$, then $\kappa_v(K)\le\frac43$ for $K=K_{3,3}$, $K=K_5$ and every vertex $v$ of $K$.
\item Let $D$ be the largest number of nonplanar blocks on a path in the block--cut-vertex tree of $H$. Then $\left(\frac34\right)^{\lceil D/2\rceil}\le Q_H(s)\le1$.
\item If $H$ has exactly $k\ge2$ nonplanar blocks, then $\left(\frac34\right)^{k-2}\le Q_H(s)\le1$.
\end{enumerate}
\end{proposition}
The bound in (b) depends only on $D$ and not on the number of blocks. For $k=3$ part (c) gives $1-\frac1m\le\nutr(H,b)\le1-\frac3{4m}$.

\begin{proof}
(a) Replacing all $x_e$ by $x_e^{-1}$ exchanges $p(1)$ and $p(2)$ and does not change $c$. So Proposition~\ref{prop:half} also gives $\frac12p(1)+p(2)\le c$. The sum of the two inequalities is $\frac32\bigl(1-p(0)\bigr)\le2c$.

Always $Q_H(s)\le1$. By Lemmas~\ref{lem:sd} and~\ref{lem:simple} it suffices to prove the lower bounds for $d=3$, $s=1$ and simple $H$.

(b) For planar $G$ we have $\kappa_v(G)=1$ by the proof of Theorem~\ref{thm:glue}(a). For a vertex $v$ of $H$ let $h(v)$ be the
largest number of nonplanar blocks on a path of the block--cut-vertex tree that starts at $v$, or at the block containing $v$ if $v$ is not a cut vertex. We show $\kappa_v(H)\le\left(\frac43\right)^{h(v)}$ by induction on the number of blocks.

If $v$ is a cut vertex, then $H=\bigvee_iH_i$ at $v$, where $v$ is not a cut vertex of $H_i$. Let $P^{(i)}$ be the part of $P_v$ in $H_i$ and $c_i$ the sum of $\Prb(P_x\ne1)$ over $x\in V(H_i)\setminus\{v\}$. Then
\[ \Prb(P_v\ne1)\le\sum_i\Prb(P^{(i)}\ne1)\le\max_i\kappa_v(H_i)\sum_ic_i . \]
If $v$ lies in only one block $B$, then $H$ is $B$ with connected graphs $G_w$ attached at the vertices $w\ne v$ of $B$, where $G_w=\{w\}$ is allowed. Let $c(G_w)$ be the sum of $q_x=\Prb(P_x\ne1)$ over $x\in V(G_w)\setminus\{w\}$, let $P^B_w$ be the part of $P_w$ in $B$, and let
$\kappa'=\max_w\kappa_w(G_w)$. Then $\Prb(P^B_w\ne1)\le q_w+\kappa_w(G_w)\,c(G_w)\le\kappa'(q_w+c(G_w))$, and
\[ \Prb(P_v\ne1)\le\kappa_v(B)\sum_{w\ne v}\Prb(P^B_w\ne1)\le\kappa_v(B)\,\kappa'\sum_{x\ne v}q_x . \]
Since $\kappa_v(B)\le\frac43$ by (a) for nonplanar $B$, and $\kappa_v(B)=1$ for planar $B$, the claim follows.

Now let $\kappa=\kappa_v(H)$. On $\cF(H,v)$ we have $1-p(1)\ge p(0)\ge1-\kappa c$. So $c+1-p(1)\ge\max(c,1-(\kappa-1)c)\ge1/\kappa$, and $Q_H(1)\ge\left(\frac34\right)^{h(v)}$ for every $v$. It remains to find $v$ with $h(v)\le\lceil D/2\rceil$.
For $D\le1$ every vertex will do. Otherwise let $v$ be a cut vertex that divides a path with $D$ nonplanar blocks into parts with $\lceil D/2\rceil$ and $\lfloor D/2\rfloor$ of them. A path that starts at $v$
and contains $r$ nonplanar blocks can be joined at $v$ to at least one of the two parts, so $r+\lfloor D/2\rfloor\le D$.

(c) Induction on $k$. For $k=2$ we have $Q_H(1)=1$ by Corollary~\ref{cor:twoblocks}(a). Let $k>2$. Choose a root in the block--cut-vertex tree and a nonplanar block $B$ at the largest distance from it, and let $v$ be the cut vertex of $B$ on the way to the root (if the root is $B$ itself, then all nonplanar blocks are at distance $0$ and $k=1$). Then
$H=H_1\vee_vH_2$, where $H_1$ consists of $B$ and all blocks behind it. These are planar, so $B$ is the only nonplanar block of $H_1$, and $\kappa_v(H_1)\le\frac43$ by the proof of (b). Theorem~\ref{thm:glue}(b) gives $Q_H(1)\ge\frac34Q_{H_2}(1)$, and $H_2$ has $k-1$ nonplanar blocks.
\end{proof}

\begin{remark}\label{rem:kappa}
The inequality $1-p(0)\le c$, that is, $\kappa_v(K)=1$, is stronger than \eqref{eq:half}. We do not know whether it holds for $K_{3,3}$ or for $K_5$; Proposition~\ref{prop:several}(a) gives $\kappa_v(K)\le\frac43$. If it holds for both graphs with $d=3$, then for $d=3$ and $s\ne0$ we have $\nutr=1-\frac1m$ for every connected graph all of whose nonplanar blocks are of type $K_{3,3}$ or $K_5$.
Indeed, the class of graphs with $\kappa_w=1$ at every vertex $w$ is then
closed under one-vertex unions $H_1\vee_vH_2$: for $w=v$ use $\Prb(P'P''\ne1)\le c_1+c_2$ for the two parts $P',P''$ of $P_v$, and for $w\in V(H_1)\setminus\{v\}$ use $\Prb(P'\ne1)\le q_v+\Prb(P''\ne1)\le q_v+c_2$. For graphs in this class
$c+1-p(s)\ge c+p(0)\ge1$ if $s\ne0$.
\end{remark}

\section{Bounds for all moduli: proof of Theorem \texorpdfstring{\ref{thm:D}}{D}}\label{sec:bound}

If $s\ne0$ and $2s=0$, then $d$ is even and $s=\frac d2$. Since $n_d(H)$ is even for every connected nonplanar graph $H$ (Proposition~\ref{prop:known}(a)), Lemma~\ref{lem:perfect} gives $Q_H(s)=0$. We now assume $2s\ne0$.
If moreover $3\mid d$ and $3\nmid s$, then $Q_{K_{3,3}}(s)=Q_{K_5}(s)=1$ by Proposition~\ref{prop:one}. In the other cases we only have bounds.

\subsection{Letters of arbitrary order}\label{sec:anyorder}

Let $H$ be a connected graph with $n$ vertices. Replace the condition $x_e^d=1$ by the condition that $x_e$ is unitary; letters of edges with a common vertex still commute. For complex numbers $\lambda_v$ of modulus $1$ let $Q_{H,\infty}(\lambda)$ be the minimum of
$\sum_v\Prb(P_v\ne\lambda_v)$ over all tracial states of the group algebra, where the probabilities are taken in the von Neumann algebra generated by the state. The minimum is attained: $\Prb(P_v=\lambda_v)$ is the infimum over $N$ of
$\tau\bigl(\bigl|\frac1N\sum_{k<N}\lambda_v^{-k}P_v^k\bigr|^2\bigr)$, hence upper semicontinuous in $\tau$, and the set of tracial states is compact. By scalar changes of the letters it depends only on $\lambda=\prod_v\lambda_v$, because $H$ is connected.

\begin{lemma}\label{lem:anyorder}
\begin{enumerate}
\item $Q_{H,d}(s)\ge Q_{H,\infty}(\om^s)$.
\item $Q_{H,\infty}(\lambda)\ge Q_{H,\infty}(\lambda^j)$ for every integer $j$.
\item Let $r$ be the order of $\om^s$, let $t\mid r$ and $t\ge2$. Then $Q_{H,d}(s)\ge Q_{H,\infty}(e^{2\pi ik/t})$ for every integer $k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) A tracial state for $d$ is a tracial state of the larger problem. (b) Let $y_e=x_e^j$. Letters $y_e,y_f$ of edges with a common vertex commute, and the products for the $y_e$ are $P_v^j$. If $P_v\xi=\lambda_v\xi$, then $P_v^j\xi=\lambda_v^j\xi$. So no violation
probability increases. (c) We have $\om^s=e^{2\pi ia/r}$ with $\gcd(a,r)=1$. Choose $j$ with $ja\equiv kr/t$ modulo $r$ and apply (a) and (b).
\end{proof}

\begin{lemma}\label{lem:sign}
If $H$ is connected and nonplanar, then $Q_{H,\infty}(-\lambda)=Q_{H,\infty}(\lambda)$ for all $\lambda$.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:known}(a) and Lemma~\ref{lem:perfect} there are $c_v\in\{0,1\}$ with odd sum and a tracial state $\sigma$ on the algebra $\cA(H)$ for $d=2$, with letters $y_e$, such that $P_v=(-1)^{c_v}$ for all $v$. Let $\tau$ be a tracial state in the problem for
$\lambda$. In the state $\tau\otimes\sigma$ the unitaries $x_e\otimes y_e$ satisfy the commutation relations. Their product at $v$ is $P_v\otimes(-1)^{c_v}$. It takes the value $(-1)^{c_v}\lambda_v$ with the probability
$\Prb(P_v=\lambda_v)$, and the product of these values is $-\lambda$. So $Q_{H,\infty}(-\lambda)\le Q_{H,\infty}(\lambda)$. Exchange $\lambda$ and $-\lambda$.
\end{proof}

\subsection{Two products of conjugates}\label{sec:twoproducts}

\begin{lemma}\label{lem:share}
Let $W=\prod_vf_v$ and $W'=\prod_vf'_v$, where each product contains every vertex once, in any order, and $f_v,f'_v$ are conjugates of $P_v$ by group elements. Suppose that $WW'=1$ follows from the commutation relations alone, and let $T$ be the set of vertices with $f_v\ne f'_v$.
If $\lambda^2\ne1$, then
\[
  Q+\sum_{v\in T}q_v\ge1,\qquad q_v=\Prb(P_v\ne\lambda_v),\quad Q=\sum_vq_v .
\]
If the automorphism group of $H$ is transitive on the vertices, then $Q_{H,\infty}(\lambda)\ge\dfrac1{1+|T|/n}$.
\end{lemma}
\begin{proof}
Let $\xi$ satisfy $f_v\xi=\lambda_v\xi$ for all $v$ and $f'_v\xi=\lambda_v\xi$ for $v\in T$. Then $W\xi=\lambda\xi$ and $W'\xi=\lambda\xi$, so $\xi=W'W\xi=\lambda^2\xi$ and $\xi=0$. Thus $n+|T|$ projections have intersection $0$, and the sum of the traces of their complements is at least $1$.
Conjugation does not change these traces. An automorphism of $H$ carries the relation to a relation for the image of $T$; if it reverses an edge $e$, replace $x_e$ by $x_e^{-1}$. The average over the group gives $Q+\frac{|T|}nQ\ge1$.
\end{proof}

\begin{theorem}\label{thm:k5bound}
Let $2s\ne0$ in $\Z_d$. Then $Q_{K_{3,3}}(s)\ge\frac35$ and $Q_{K_5}(s)\ge\frac59$. More precisely, for letters of arbitrary order, $\lambda^2\ne1$ and every tracial state we have $2Q\ge1+q_u$ for every vertex $u$ of $K_5$, and $2Q\ge1+q_u+q_w$ for every edge $uw$ of $K_{3,3}$.
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:anyorder}(a) the first statement follows from the second. \emph{The graph $K_5$.} Let the vertices be $0,\dots,4$, let $x_{uv}$ with $u<v$ be the letters, and let $P_u$ contain $x_{uv}$ and $P_v$ contain $x_{uv}^{-1}$. Put $a=x_{04}$ and $c=x_{02}$. We claim
\begin{align*}
 W&=(aP_1a^{-1})\,P_0\,(c^{-1}P_3c)\,(c^{-1}P_4c)\,(aP_2a^{-1})=a\,(x_{14}x_{23}^{-1}x_{14}^{-1}x_{23})\,a^{-1},\\
 W'&=(aP_3a^{-1})\,P_0\,(c^{-1}P_1c)\,P_2\,P_4=a\,(x_{23}^{-1}x_{14}x_{23}x_{14}^{-1})\,a^{-1}.
\end{align*}
The letters $a,c$ commute with each other and with $P_0$. So $a^{-1}Wa=P_1\cdot P_0a^{-1}c^{-1}\cdot P_3P_4\cdot ca\cdot P_2$ and $P_0a^{-1}c^{-1}=x_{01}x_{03}$. Further
\[
 P_1x_{01}=x_{12}x_{13}x_{14},\quad x_{03}P_3P_4=x_{13}^{-1}x_{23}^{-1}x_{04}^{-1}x_{14}^{-1}x_{24}^{-1},\quad caP_2=x_{04}x_{12}^{-1}x_{23}x_{24} .
\]
In the product of these three words $x_{13}$ cancels, since it commutes with $x_{14}$; then $x_{04}$ cancels, since it commutes with $x_{14}$ and $x_{24}$; then $x_{24}$, since it commutes with $x_{12}$ and $x_{23}$; and then $x_{12}$, since it commutes with $x_{14}$ and
$x_{23}$. What remains is $x_{14}x_{23}^{-1}x_{14}^{-1}x_{23}$.

For $W'$ we have $a^{-1}W'a=P_3\cdot P_0a^{-1}c^{-1}\cdot P_1\cdot cP_2\cdot P_4a$ with
\[
 P_3x_{03}=x_{13}^{-1}x_{23}^{-1}x_{34},\quad x_{01}P_1=x_{12}x_{13}x_{14},\quad cP_2=x_{12}^{-1}x_{23}x_{24},\quad P_4a=x_{14}^{-1}x_{24}^{-1}x_{34}^{-1}.
\]
In the product $x_{12}$, $x_{13}$, $x_{24}$ and $x_{34}$ cancel, because $x_{12}$ commutes with $x_{13},x_{14}$, the letter $x_{13}$ with $x_{23},x_{34}$, the letter $x_{24}$ with $x_{14}$, and $x_{34}$ with $x_{14},x_{23}$. What remains is
$x_{23}^{-1}x_{14}x_{23}x_{14}^{-1}$. So $WW'=1$. Only $P_0$ occurs with the same conjugator, so $T=\{1,2,3,4\}$, and Lemma~\ref{lem:share} gives $Q+(Q-q_0)\ge1$. By symmetry $2Q\ge1+q_u$ for every $u$, and the average is $2Q\ge1+\frac15Q$.

\emph{The graph $K_{3,3}$.} Let $0,1,2$ be the rows and $3,4,5$ the columns, let rows contain $x_{ij}$ and columns $x_{ij}^{-1}$, and put $a=x_{04}$, $c=x_{05}$. Now
\begin{align*}
 W&=(aP_1a^{-1})(aP_3a^{-1})\,P_0\,(c^{-1}P_2c)(c^{-1}P_4c)(aP_5a^{-1})=a\,(x_{14}x_{25}x_{14}^{-1}x_{25}^{-1})\,a^{-1},\\
 W'&=(aP_2a^{-1})(aP_3a^{-1})\,P_0\,(c^{-1}P_1c)\,P_5\,P_4=a\,(x_{25}x_{14}x_{25}^{-1}x_{14}^{-1})\,a^{-1}.
\end{align*}
Here $P_0a^{-1}c^{-1}=x_{03}$, and therefore
\[
 a^{-1}Wa=P_1\,(P_3x_{03})\,P_2\,(P_4a)\,(cP_5)=x_{13}x_{14}x_{15}\cdot x_{13}^{-1}x_{23}^{-1}\cdot x_{23}x_{24}x_{25}\cdot x_{14}^{-1}x_{24}^{-1}\cdot x_{15}^{-1}x_{25}^{-1},
\]
where $x_{13},x_{23},x_{24}$ and then $x_{15}$ cancel, and
\[
 a^{-1}W'a=P_2\,(P_3x_{03})\,P_1\,(cP_5)\,(P_4a)=x_{23}x_{24}x_{25}\cdot x_{13}^{-1}x_{23}^{-1}\cdot x_{13}x_{14}x_{15}\cdot x_{15}^{-1}x_{25}^{-1}\cdot x_{14}^{-1}x_{24}^{-1},
\]
where $x_{23},x_{13},x_{15}$ and then $x_{24}$ cancel. Again $WW'=1$, the vertices $0$ and $3$ have the same conjugators in both products, and $T=\{1,2,4,5\}$. So $2Q\ge1+q_0+q_3$, and by symmetry this holds for every edge. The average over the nine edges is $2Q\ge1+\frac13Q$.
\end{proof}

\subsection{Better bounds for all moduli}\label{sec:arc}

\begin{theorem}[computer-assisted]\label{thm:arc}
\begin{enumerate}
\item Let $\lambda=e^{2\pi it}$ with $t\in\{\frac15,\frac27\}$ or $\frac29\le t\le\frac4{15}$. Then $Q_{K_{3,3},\infty}(\lambda)\ge\frac56$ and $Q_{K_5,\infty}(\lambda)\ge\frac45$.
\item For $\lambda=e^{2\pi i/3}$ we have $Q_{K_{3,3},\infty}(\lambda)\ge\frac45$ and $Q_{K_5,\infty}(\lambda)\ge\frac34$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:alld}
Let $2s\ne0$ in $\Z_d$, and let $r$ be the order of $\om^s$.
\begin{enumerate}
\item If $r\notin\{3,6\}$, then $\frac56\le Q_{K_{3,3}}(s)\le1$ and $\frac45\le Q_{K_5}(s)\le1$. This holds in particular whenever $3\nmid d$.
\item If $r\in\{3,6\}$, then $Q_{K_{3,3}}(s)\ge\frac45$ and $Q_{K_5}(s)\ge\frac34$, and both numbers are $1$ if $3\nmid s$.
\item Let $H$ be a connected graph with $m$ vertices whose blocks are planar except one, which is of type $K_{3,3}$ or $K_5$, let $\sum_vb_v=s$ and $r\notin\{3,6\}$. Then
$1-\frac1m\le\nutr(H,b)\le1-\frac5{6m}$ for $K_{3,3}$, and $1-\frac1m\le\nutr(H,b)\le1-\frac4{5m}$ for $K_5$. In particular $\frac56\le\nutr(K_{3,3},b)\le\frac{31}{36}$ and $\frac45\le\nutr(K_5,b)\le\frac{21}{25}$.
\end{enumerate}
\end{corollary}
\begin{proof}
Since $2s\ne0$, we have $r\ge3$. (a) If $r\notin\{3,6\}$, then $r$ is divisible by $4$, by $9$ or by a prime $p\ge5$. By Lemma~\ref{lem:anyorder}(c) it suffices to find a multiple $t$ of $\frac14$, $\frac19$ or $\frac1p$ in the set of Theorem~\ref{thm:arc}(a). Take $\frac14$, $\frac29$, $\frac15$, $\frac27$.
For $p=11$ use $\frac8{11}$: by Lemma~\ref{lem:sign} it gives the same number as $\frac8{11}-\frac12=\frac5{22}$, and $\frac29<\frac5{22}<\frac4{15}$.
For $p\ge13$ choose the integer $k$ with
$4k=p\pm1$. Then $|\frac kp-\frac14|=\frac1{4p}\le\frac1{52}$. For $p=13$ this is $\frac3{13}>\frac29$, and for $p\ge17$ the distance is at most $\frac1{68}<\frac1{60}=\frac4{15}-\frac14$ and $\frac14-\frac1{68}>\frac29$.
(b) The first part is Theorem~\ref{thm:arc}(b) with Lemma~\ref{lem:anyorder}(c); the second is Proposition~\ref{prop:one}. (c) Use Lemma~\ref{lem:simple}, Corollary~\ref{cor:oneblock} and $\nutr=1-Q/m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:arc} (computer-assisted)]
Let $n$ be the number of vertices and $\lambda_v=e^{2\pi it/n}$ for all $v$. For a tracial state $\tau$ let $e_v$ be the projection $1\{P_v=\lambda_v\}$ in the von Neumann algebra generated by $\tau$, so that $Q=n-\sum_v\tau(e_v)$. We evaluate $\tau$ on words in the letters and the $e_v$, and average the values
over the automorphisms of $H$ (a letter is replaced by its inverse if its edge is reversed) and over the reversal of words. The averages have the following properties. They do not change if commuting neighbours are exchanged, if a word is rotated cyclically, if $e_v^2$ is replaced by $e_v$, or under the
symmetries; if $P_v^{k}$ next to $e_v$ is removed, they change by the factor $e^{2\pi ikt/n}$; and the adjoint word has the conjugate value. These rules divide the words into classes. For a representative $w_c$ of the class $c$ let $z_c$ be its average. Then the average of every word of the class is
$e^{2\pi ikt/n}z_c$ or $e^{2\pi ikt/n}\bar z_c$ with a known integer $k$. We have $|z_c|\le1$, and $z_1=1$ for the class of the empty word. For $178$ classes for $K_{3,3}$ and $158$ classes for $K_5$ the rules carry $w_c$ to its adjoint, always with the factor $1$, and $z_c$ is real.

Now let $u_1,u_2,\dots$ be words, divided into finite lists, here called blocks, and let $Z_b$ be a positive semidefinite matrix for every block $b$. Then $\sum_{i,j}(Z_b)_{ji}\,\tau(u_i^*u_j)\ge0$, and therefore
\[
 \sum_v\tau(e_v)\le\sum_v\tau(e_v)+\sum_b\sum_{i,j}(Z_b)_{ji}\,\tau(u_i^*u_j)=\Real\sum_cr_c(t)z_c,\qquad r_c(t)=\sum_kA_{c,k}\,e^{2\pi ikt/n},
\]
where the $A_{c,k}$ are linear in the entries of the matrices. If $z_c$ is real, we replace $r_c$ by its real part. We obtain
\begin{equation}\label{eq:arcbound}
 Q\ge n-\Real r_1(t)-\sum_{c\ne1}|r_c(t)| .
\end{equation}

For $K_{3,3}$ there are $28$ blocks of size up to $415$ and $937$ classes, and for $K_5$ there are $52$ blocks of size up to $136$ and $539$ classes. Matrices are given at the single points $\frac15,\frac27,\frac13$, at the nodes $\frac29,\frac{11}{45},\frac4{15}$ for $K_{3,3}$, and at the nodes
$\frac29,\frac7{30},\frac{11}{45},\frac{23}{90},\frac4{15}$ for $K_5$. Between two neighbouring nodes we take the convex combination of the two matrices, which is again positive; then the $A_{c,k}$ are linear functions of $t$ and \eqref{eq:arcbound} is an explicit function of $t$.

The first check uses only integers and ball arithmetic, the second also floating-point numbers with error bounds.
\begin{itemize}
\item \emph{Positivity.} The entries of $Z_b$ are Gaussian integers divided by $2^{44}$. Let $M$ be the real symmetric integer matrix of twice the size that represents $2^{44}Z_b$. The program finds an integer matrix $L$ such that $2^{56}M-LL^{T}$, computed exactly, has positive diagonal and is strictly diagonally dominant.
\item \emph{Single points.} The right-hand side of \eqref{eq:arcbound} is enclosed in a ball of precision $80$ bits.
\item \emph{Intervals.} Every interval between two nodes is divided into $400$ cells. On a cell with centre $t_0$ and radius $h$ we use $|r(t)|\le|r(t_0)|+h\,|r'(t_0)|+\frac{h^2}2\sup|r''|$, with an explicit bound for $r''$.
\end{itemize}
Rounded down, the bounds at $\frac15$, on $[\frac29,\frac4{15}]$, at $\frac27$ and at $\frac13$ are $0.8352$, $0.8366$, $0.8457$, $0.8059$ for $K_{3,3}$, and $0.8005$, $0.8085$, $0.8072$, $0.7703$ for $K_5$.
The table of classes was computed by two programs with different code, and the two tables agree in all $170\,216$ and $35\,339$ entries. In addition it was tested on random representations of dimension $8$ and $32$ in which every $P_v$ has the eigenvalue $\lambda_v$.
\end{proof}

Parts (a) and (b) of Corollary~\ref{cor:alld} give Theorem~\ref{thm:D}.

\section{Perfect solutions for \texorpdfstring{$K_{3,n}$}{K3,n}}\label{sec:k3n}

In this section we prove Theorem~\ref{thm:E}(c)--(e). Only the statement on $K_{1,2,2,2}$ uses a computer.

\subsection{Notation}
Let $n\ge3$. Orient every edge of $K_{3,n}$ from the part of size $3$ to the part of size $n$. The edges form a $3\times n$ array with the rows $a_j,b_j,c_j$, $1\le j\le n$; rows and columns correspond to the vertices.
Let $G_{n,d}$ be the group with these generators and the following relations: every generator has order dividing $d$; the entries of a row commute; the entries of a column commute; $a_jb_jc_j=1$ for all $j$; $\prod_jb_j=\prod_jc_j=1$; and
\[ J:=\prod_ja_j\quad\text{is central}. \]
This is the group $\Gamma_d(K_{3,n},b)$ with $b=1$ at the vertex of row $a$ and $b=0$ elsewhere, so the order of $J$ in $G_{n,d}$ is $n_d(K_{3,n})$. The centrality of $J$ is part of the definition and does not follow from the other relations.
We write $\varepsilon_j$ for the $j$-th unit vector and $\mathbf 1=(1,\dots,1)$.

\subsection{A solution for every prime}
\begin{theorem}\label{thm:poly}
Let $p$ be a prime and $n\ge2p-1$. Then $n_p(K_{3,n})=p$, and $\nutr(K_{3,n},b)=1$ for $d=p$ and every $b$. For $n=2p-1$ there is an irreducible solution with $J=e^{-2\pi i/p}$ by monomial matrices of size $p^{2p-2}$.
\end{theorem}
\begin{proof}
Let $n=2p-1$, let $e_k$ be the elementary symmetric polynomials in $x=(x_1,\dots,x_n)\in\mathbb F_p^n$, and let $F=e_1+e_p$. We first show
\begin{equation}\label{eq:inv}
F(x+\mathbf 1)=F(x).
\end{equation}
We have $e_1(x+\mathbf 1)=e_1(x)+2p-1=e_1(x)-1$ and $e_p(x+\mathbf 1)=\sum_{i=0}^p\binom{n-i}{p-i}e_i(x)$. By Lucas' theorem $\binom{2p-1}p\equiv1$, and for $1\le i\le p-1$ we have $n-i=p+(p-1-i)$ and
$0<p-i<p$, so $\binom{n-i}{p-i}\equiv\binom{p-1-i}{p-i}=0$ modulo $p$. Hence $e_p(x+\mathbf 1)=e_p(x)+1$, and \eqref{eq:inv} follows.

Let $f_j(x)=F(x+\varepsilon_j)-F(x)=1+e_{p-1}(x_1,\dots,\widehat{x_j},\dots,x_n)$. By \eqref{eq:inv} $F$ and $f_j$ are functions on $X=\mathbb F_p^n/\langle\mathbf 1\rangle$. Let
$\om=e^{2\pi i/p}$. On the space of functions on $X$, of dimension $p^{2p-2}$, put
\[ a_j=\text{multiplication by }\om^{f_j},\qquad (b_j\psi)(x)=\psi(x+\varepsilon_j),\qquad c_j=(a_jb_j)^{-1}. \]
\emph{Columns.} $f_j$ does not depend on $x_j$, so $a_j$ and $b_j$ commute, and $a_j^p=b_j^p=c_j^p=1$.
\emph{Rows $a$ and $b$.} The entries of each row commute, and $\prod_jb_j$ is the translation by $\mathbf 1$, which is $1$ on $X$.
\emph{Row $c$.} We have $(a_jb_j\psi)(x)=\om^{F(x+\varepsilon_j)-F(x)}\psi(x+\varepsilon_j)$. If $M$ is the multiplication by $\om^F$, then $a_jb_j=M^{-1}b_jM$. So the
$a_jb_j$ commute and have product $1$.
\emph{Product of row $a$.} In $\sum_je_{p-1}(\dots,\widehat{x_j},\dots)$ every monomial of $e_{p-1}$ occurs $n-(p-1)=p$ times. So $\sum_jf_j=n=-1$ in $\mathbb F_p$, and $J=\om^{-1}$ is a scalar.

\emph{Irreducibility.} The algebra generated contains the multiplications by $\om^{f_j(x+s)}$ for all $s$, hence by $\om^h$ for all iterated differences $h$ of the $f_j$. For $p=2$ we have
$f_1-f_2=x_2-x_1$. For $p\ge3$ the differences of order $p-2$ of $f_j$ are, up to a constant, the sums of $p$ of the $n-1$ coordinates $x_i$, $i\ne j$; since $p\le n-2$, the differences of two such sums give all
$x_i-x_k$. These functions separate the points of $X$, and the translations are transitive on $X$. So a matrix that commutes with all generators is scalar.

For $n>2p-1$ put $a_j=b_j=c_j=1$ for $j\ge2p$. Finally $J^p=\prod_ja_j^p=1$, so $n_p=p$, and the value is $1$ for every $b$ by Lemma~\ref{lem:perfect}.
\end{proof}
For $p=2$ this is a solution of dimension $4$ for $K_{3,3}$, a magic square. For $p=3$ it is a solution of dimension $81$ for $K_{3,5}$.
The group generated by these matrices has class exactly $p$, so the bound on the class in Theorem~\ref{thm:nilpotent} is sharp for every prime $p$. Indeed, the $f_j$ have degree $p-1$, and a commutator with a translation lowers the degree of the exponent, so commutators of length $p+1$ are $1$.
A graph with a $K_{3,2p-1}$ minor has $p\mid n_p$ by Lemma~\ref{lem:minor}.

\subsection{Three columns}
Let $d$ be arbitrary. For $i\ne j$ put $t_{ij}=a_j^{-1}b_ia_jb_i^{-1}$ in $G_{n,d}$. For $x\in\Z^n$ let $b^x=\prod_ib_i^{x_i}$, and for $g\in G_{n,d}$ let $g(x)=b^xgb^{-x}$. Then
$g(x+\mathbf 1)=g(x)$.
\begin{lemma}\label{lem:t}
$t_{ij}=t_{ji}$. This element commutes with all entries of the columns $i$ and $j$, and it does not change if the rows are permuted cyclically, $a\to b\to c\to a$. Moreover
$a_j(x+m\varepsilon_i)=a_j(x)\,t_{ij}(x)^m$ for $m\in\Z$; $a_j(x)$ does not depend on $x_j$, and $t_{ij}(x)$ does not depend on $x_i,x_j$.
\end{lemma}
\begin{proof}
Multiply $a_ib_ia_jb_j=a_jb_ja_ib_i$, which holds since $c_i,c_j$ commute, by $a_i^{-1}a_j^{-1}$ on the left and by $b_i^{-1}b_j^{-1}$ on the right. This gives
$a_j^{-1}b_ia_jb_i^{-1}=a_i^{-1}b_ja_ib_j^{-1}$, that is, $t_{ij}=t_{ji}$. Now $a_i$ commutes with $a_j$ and $b_i$, so with $t_{ij}$, and $b_j$ commutes with $a_j$ and $b_i$, so with
$t_{ij}$; by symmetry so do $a_j$ and $b_i$, and hence $c_i,c_j$. The cyclic image of $t_{ij}$ is, with $c_i=b_i^{-1}a_i^{-1}$,
$b_j^{-1}c_ib_jc_i^{-1}=b_i^{-1}(b_j^{-1}a_i^{-1}b_ja_i)b_i=b_i^{-1}(b_j^{-1}t_{ji}b_j)b_i=t_{ij}$. The other statements follow from $b_ia_jb_i^{-1}=a_jt_{ij}$.
\end{proof}

\begin{lemma}\label{lem:curv}
Let $d$ be odd and let $i,j,k$ be distinct. Then $t_{ik}$ and $t_{jk}$ commute, and $b_it_{jk}b_i^{-1}=t_{jk}\rho_{ijk}$, where $\rho_{ijk}$ is symmetric in $i,j,k$, commutes with
$t_{ij},t_{ik},t_{jk},b_i,b_j,b_k$, and satisfies $\rho_{ijk}^d=1$.
\end{lemma}
\begin{proof}
Let $U(y)=t_{ik}(y\varepsilon_j)$ and $V(x)=t_{jk}(x\varepsilon_i)$, $x,y\in\Z$. Compute $a_k(z+\varepsilon_i+\varepsilon_j)$ for $z=x\varepsilon_i+y\varepsilon_j$ in two ways, and do the same for
$a_k^{-1}$. By Lemma~\ref{lem:t}
\begin{equation}\label{eq:R}
U(y)V(x+1)=V(x)U(y+1),\qquad V(x+1)U(y)=U(y+1)V(x)\qquad(x,y\in\Z).
\end{equation}
The first equation gives $U(y+1)=V(x)^{-1}U(y)V(x+1)$; the second one, at $x+1$, gives $U(y)=V(x+2)^{-1}U(y+1)V(x+1)$. Together
\[ U(y)\,V(x+1)^2\,U(y)^{-1}=V(x)V(x+2). \]
The right-hand side does not depend on $y$. We have $t_{ij}^d=1$, because $a_j$ and $b_ia_jb_i^{-1}=a_jt_{ij}$ have order dividing $d$ and $a_j$ commutes with $t_{ij}$. As $d$ is odd, $V(x+1)$ is a power of its square. So $U(y)^{-1}U(y')$ commutes with $V(x)$ for all $x,y,y'$. By symmetry
$V(x)^{-1}V(x')$ commutes with all $U(y)$.

Write $U(y+1)=U(y)r$ and $V(x+1)=V(x)q$. Then $r$ commutes with all $V(x)$, hence with $q$, and $q$ commutes with all $U(y)$. Let $\kappa=U(y)^{-1}V(x)^{-1}U(y)V(x)$. The
equations~\eqref{eq:R} become $\kappa q=r$ and $q=\kappa r$, so $\kappa^2=1$, and $\kappa=rq^{-1}$ commutes with $r$ and $q$. Replacing $U(y)$ by $U(y)r$ changes $\kappa$ into
$r^{-1}\kappa r=\kappa$, and similarly for $V(x)q$; so $\kappa$ does not depend on $x,y$. As $r$ depends only on $y$, $q$ only on $x$, and $r=\kappa q$, both are constant. So
$U(y+d)=U(y)r^d$, and $b_j^d=1$ gives $r^d=1$; likewise $q^d=1$. Hence $\kappa^d=1$, so $\kappa=1$ and $r=q$.

Thus $U(0)=t_{ik}$ and $V(0)=t_{jk}$ commute, and $\rho_{ijk}:=q=r$ satisfies $b_it_{jk}b_i^{-1}=t_{jk}\rho_{ijk}$ and $b_jt_{ik}b_j^{-1}=t_{ik}\rho_{ijk}$. Applied to all pairs from
$\{i,j,k\}$ this gives the symmetry. Being constant in $x$ and $y$, $\rho_{ijk}$ commutes with $b_i$ and $b_j$; it also commutes with $t_{ik}$ and $t_{jk}$. The rest follows by symmetry.
\end{proof}

\subsection{\texorpdfstring{$K_{3,5}$}{K3,5} for odd \texorpdfstring{$d$}{d}}
\begin{theorem}\label{thm:K35}
Let $d$ be odd. Then $J^3=1$ in $G_{5,d}$. Consequently $n_d(K_{3,5})=\gcd(3,d)$.
\end{theorem}
\begin{proof}
\emph{Step 1: one element $\rho_b$.} Since $\mathbf 1$ acts trivially, $a_3(m(\varepsilon_1+\varepsilon_2))=a_3(-m(\varepsilon_4+\varepsilon_5))$. By the two lemmas, for $m=\pm1$,
\[ (t_{13}t_{23})^m\rho_{123}=(t_{34}t_{35})^{-m}\rho_{345}. \]
All elements $t_{i3}$ commute with each other. Comparing $m=1$ and $m=-1$ we get $S^2=1$ for $S=t_{13}t_{23}t_{34}t_{35}$; as $S^d=1$, $S=1$, and then $\rho_{123}=\rho_{345}$. By symmetry
\begin{equation}\label{eq:row}
\prod_{j\ne i}t_{ij}=1\quad(1\le i\le5),
\end{equation}
and $\rho_{ijk}=\rho_{klm}$ whenever $\{i,j,k,l,m\}=\{1,\dots,5\}$. The ten triples with this relation form the Petersen graph, which is connected. So all $\rho_{ijk}$ are equal to one
element $\rho_b$, which commutes with all $t_{ij}$ and all $b_i$. The cyclic symmetry of the rows gives elements $\rho_c$ and $\rho_a$ in the same way, since we used only that the product of the row is central: $a_it_{jk}a_i^{-1}=t_{jk}\rho_a$, and $\rho_a$ commutes with all $t_{ij}$ and all $a_i$; similarly for $c$.

\emph{Step 2: all $t_{ij}$ commute.} By Lemma~\ref{lem:curv} only disjoint pairs such as $t_{12}$, $t_{34}$ need to be considered. By \eqref{eq:row} for $i=1,2,5$ and
Lemma~\ref{lem:curv}, $t_{34}$ commutes with $t_{12}t_{15}$, $t_{12}t_{25}$ and $t_{15}t_{25}$, hence with $t_{12}^2=(t_{12}t_{15})(t_{12}t_{25})(t_{15}t_{25})^{-1}$, hence with $t_{12}$. The
product of all ten $t_{ij}$ $(i<j)$ has square $1$ by \eqref{eq:row}, so it is $1$.

\emph{Step 3: $\rho_a^3=\rho_b^3=\rho_c^3=1$.} Conjugate $J=\prod_ja_j$ by $b_1$: $\prod_{j=2}^5(a_jt_{1j})=\prod_{j=2}^5a_j$. Move the $t$'s to the right with
$t_{1j}a_k=a_kt_{1j}\rho_a^{-1}$; there are $3+2+1$ moves, so $\rho_a^{-6}\prod_jt_{1j}=1$, that is, $\rho_a^6=1$. As $d$ is odd, $\rho_a^3=1$. The argument uses only that the product of the row
is central, so it holds for the other rows.

\emph{Step 4: the $\rho$'s are central and $\rho_a\rho_b\rho_c=1$.} We have $c_i^{-1}=a_ib_i=b_ia_i$ and $c_i^{-1}t_{jk}c_i=t_{jk}\rho_c^{-1}$. So
\[ a_i\rho_ba_i^{-1}=\rho_a^{-1}\rho_c^{-1},\qquad b_i\rho_ab_i^{-1}=\rho_b^{-1}\rho_c^{-1}, \]
and the cyclic images of the second formula include $a_i\rho_ca_i^{-1}=\rho_a^{-1}\rho_b^{-1}$. Hence all $a_i$ act in the same way on the group $\langle\rho_a,\rho_b,\rho_c\rangle$, by an
automorphism $\varphi$ with $\varphi(\rho_a)=\rho_a$ and $\varphi^2(\rho_b)=\rho_a^{-1}\varphi(\rho_c)^{-1}=\rho_a^{-1}\rho_b\rho_a$. So
$\varphi^6(\rho_b)=\rho_a^{-3}\rho_b\rho_a^3=\rho_b$. Since $J=\prod a_i$ is central, $\varphi^5=1$. So $\varphi(\rho_b)=\rho_b$, that is, $\rho_b=\rho_a^{-1}\rho_c^{-1}$, and
$\varphi^2(\rho_b)=\rho_b$ shows that $\rho_a$ and $\rho_b$ commute. So $\rho_b$ commutes with all $a_i$ and all $b_i$ and is central; by cyclic symmetry all three are central, and
$\rho_a\rho_b\rho_c=1$.

\emph{Step 5: $J=\rho_a\rho_b^{-1}$.} We have
$\prod_{k}a_k(\varepsilon_1+\dots+\varepsilon_{k-1})=\prod_k(a_kb_k)\,\bigl(\prod_kb_k\bigr)^{-1}=\prod_kc_k^{-1}=1$ (products in the order $k=1,\dots,5$). By the lemmas
$a_k(\varepsilon_1+\dots+\varepsilon_{k-1})=a_k\prod_{i<k}t_{ik}\cdot\rho_b^{\binom{k-1}2}$. Move all $t$'s to the right: the $k-1$ elements $t_{ik}$ pass $5-k$ elements $a_l$, which gives
$\rho_a^{-10}$ because $\sum_k(k-1)(5-k)=10$; and $\sum_k\binom{k-1}2=10$. The product of all $t_{ij}$ is $1$. So $1=J\rho_a^{-10}\rho_b^{10}=J\rho_a^{-1}\rho_b$. By Step~3, $J^3=1$.

\emph{Conclusion.} The order of $J$ divides $3$, and it divides $d$ because $J=\prod a_j$ with commuting factors. If $3\mid d$, the solution of Theorem~\ref{thm:poly} for $p=3$ satisfies
$x^d=1$ for all generators $x$ and has $J$ of order $3$.
\end{proof}

So $n_3(K_{3,5})=3$, but $n_q(K_{3,5})=1$ for every prime $q\ge5$. This gives an affirmative answer to \cite[Problem~3.12]{SlofstraZhang2024}: for odd primes the property that $J$ has full order depends on the prime.

\begin{corollary}\label{cor:K35min}
Let $d$ be odd and $3\mid d$. Then $n_d(H)=1$ for every proper connected minor $H$ of $K_{3,5}$. So $K_{3,5}$ is a minor-minimal graph with $n_d\ne1$.
\end{corollary}
\begin{proof}
By Lemma~\ref{lem:minor} it suffices to consider $K_{3,5}-e$ and $K_{3,5}/e$, where $e$ is the edge of $a_5$. We put $b=1$ at the vertex of row $a$, respectively at the new vertex. A solution for $K_{3,5}-e$ is a solution for $K_{3,5}$ with
$a_5=1$; then $t_{i5}=1$ for $i\le4$. A solution for $K_{3,5}/e$ gives one for $K_{3,5}$ with the same $J$: define $a_5$ by $a_5b_5c_5=1$; it commutes with all edges at the new vertex. In the
contracted graph $a_j$ $(j\le4)$ also commutes with $b_5$, since both edges meet the new vertex, so again $t_{5j}=1$ for $j\le4$. In both cases $\rho_b=1$, since
$b_1t_{25}b_1^{-1}=t_{25}\rho_b$, and in the same way $\rho_a=1$. So $J=1$ by Step~5.
\end{proof}
The value $1$ for the proper minors also follows from Proposition~\ref{prop:known}(b), because $K_{3,5}$ is one of the $35$ minor-minimal graphs that do not embed in the projective plane \cite{Archdeacon1981,GHW1979}.

\begin{theorem}\label{thm:dim}
Let $d$ be odd, $3\mid d$, and let unitary matrices satisfy the relations of $G_{5,d}$ with $J=\zeta$, $\zeta=e^{\pm2\pi i/3}$. Then their size is divisible by $81$. The size $81$ is attained.
\end{theorem}
\begin{proof}
By Step~4 above $\rho_a,\rho_b$ are central of order dividing $3$, so the space splits into invariant subspaces on which they are scalars; consider one of them. Since $\rho_a\rho_b^{-1}=J\ne1$, one of the two, say
$\rho_b$, is $\ne1$ (the other case is the same with $a_i$ in place of $b_i$). The ten commuting matrices $t_{jk}$ have a joint eigenspace decomposition. Conjugation by $b_i$ multiplies $t_{jk}$ by
$\rho_b$ if $i\notin\{j,k\}$ and fixes it otherwise. So $b_i$ maps joint eigenspaces to joint eigenspaces, and the list of eigenvalues changes by a power of $\rho_b$ whose exponents are, up to a common sign, the vector
$v_i=([i\notin\{j,k\}])_{jk}\in\mathbb F_3^{10}$. If $\sum_ic_iv_i=0$, then $c_j+c_k=\sum_ic_i$ for all $j<k$, so all $c_i$ are equal; and $\sum_iv_i=(3,\dots,3)=0$. So the $v_i$ span a
space with $81$ elements, and the joint eigenspaces fall into orbits of $81$ spaces of equal dimension. The size $81$ is attained by Theorem~\ref{thm:poly}; for the other sign take the complex conjugate matrices.
\end{proof}

\subsection{\texorpdfstring{$K_{1,2,2,2}$}{K1,2,2,2}}
\begin{proposition}[computer-assisted]\label{prop:K1222}
We have $n_3(K_{1,2,2,2})=3$, and $3\mid n_d(K_{1,2,2,2})$ whenever $3\mid d$. If $d$ is odd, then $n_d(H)=1$ for every proper connected minor $H$ of $K_{1,2,2,2}$. So for odd $d$ divisible by $3$ the graph $K_{1,2,2,2}$ is a minor-minimal graph with $n_d\ne1$.
\end{proposition}
\begin{proof}
The file \texttt{wit\_K1222\_d3.json} contains $18$ lower unitriangular $21\times21$ matrices $x_e$ over $\mathbb F_3$ with $x_e^3=1$ that satisfy all relations of $L_3(K_{1,2,2,2})$ and $P_w=1$ for all vertices $w$ except the vertex $v$ of degree $6$, while $P_v\ne1$ commutes with all $x_e$. Two independent programs check this from the definition.
The matrices generate a finite $3$-group in which $P_v$ is central of order $3$, and $J\mapsto P_v$ defines a homomorphism of $\Gamma_3(K_{1,2,2,2},b)$ with $b_v=1$ and $b_w=0$ for $w\ne v$. So $n_3=3$. If $3\mid d$, the matrices also satisfy the relations for $d$.

Let $d$ be odd. By Lemma~\ref{lem:minor} it suffices to delete or to contract one edge. Let the vertices be $0,\dots,6$ with $v=0$ and with the non-adjacent pairs $14$, $25$, $36$. The automorphism group has two orbits on the edges, the edges at $v$ and the others, so there are four graphs to consider.
Each of them has a planar two-fold cover with the vertices $(x,i)$, $i\in\Z_2$: the edge $xy$ lifts to the two edges $(x,i)(y,i+1)$ if it is in the following list, and to $(x,i)(y,i)$ otherwise. Parallel edges are replaced by one edge, which does not change $n_d$ (Lemma~\ref{lem:simple}).
\begin{center}\begin{tabular}{@{}ll@{}}
\toprule
graph & crossed edges\\
\midrule
$K_{1,2,2,2}-01$ & $13,\ 15,\ 23,\ 24,\ 45,\ 56$\\
$K_{1,2,2,2}/01$ (the new vertex is $0$) & $23,\ 45,\ 46$\\
$K_{1,2,2,2}-12$ & $13,\ 15,\ 24,\ 34,\ 46,\ 56$\\
$K_{1,2,2,2}/12$ (the new vertex is $1$) & $13,\ 15,\ 45,\ 46$\\
\bottomrule
\end{tabular}\end{center}
Plane drawings of the four covers are given as rotation systems in the archive. By Proposition~\ref{prop:cover} $n_d(H)$ divides $2$; it also divides $d$. So $n_d(H)=1$.
\end{proof}

The value $1$ for the proper minors also follows from Proposition~\ref{prop:known}(b), because $K_{1,2,2,2}$ is another of the $35$ graphs in~\cite{Archdeacon1981,GHW1979}. The equality $n_3(K_{1,2,2,2})=3$ was known \cite{Correia2026}. Together with Proposition~\ref{prop:cover} and the parity theorem of~\cite{ArchdeaconRichter1990} it gives again that $6\mid k$ if $K_{1,2,2,2}$ has a planar $k$-fold cover \cite{DdBGEMS2025,Correia2026}.

\section{Certificates and questions}\label{sec:data}

\subsection{Format of the certificates}\label{sec:format}
Each certificate is a compressed JSON file. It lists the oriented edges of the graph and, for every part in \eqref{eq:cert} or \eqref{eq:certhalf}, the words $u_i$, each as a list of pairs [edge, exponent], and the matrices $N$ and $Y$ in terms of integer matrices. The numerical solution of the semidefinite program was rounded, and a sparse correction of $Y$ makes the identity exact.
The full description of the fields is in the archive. The way in which the certificates were found plays no role in the proof.

\begin{table}[ht]
\caption{The four certificates. The file names begin with \texttt{cert\_exact\_} and end with \texttt{.json.gz}.}\label{tab:cert}
\begin{tabular}{@{}lllll@{}}
\toprule
&$K_{3,3}$&$K_5$&$K_{3,3}$&$K_5$\\
\midrule
identity&\eqref{eq:cert}&\eqref{eq:cert}&\eqref{eq:certhalf}&\eqref{eq:certhalf}\\
file&\texttt{k33}&\texttt{k5}&\texttt{two33\_d3}&\texttt{k5half}\\
size in bytes&$1\,338\,906$&$874\,283$&$5\,955\,884$&$1\,418\,433$\\
sizes $n\times r$ of $N$&$409\times351$,&$350\times290$&$409\times351$, $468\times417$,&$350\times290$\\
&$396\times363$&&$393\times339$&\\
orbits of words&$542$&$657$&$4285$&$2895$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The files for Theorem \texorpdfstring{\ref{thm:arc}}{on all moduli}}\label{sec:arcdata}
For each of the two graphs there is a text file with the words of every block, in which the letters and the projections $e_v$ are given by pairs of integers, and a file with the integer matrices $2^{44}Z_b$ for all nodes. One program computes the table of
classes from the words, and another one checks positivity and the bounds. A second pair of programs repeats both steps without using the code of the first. A script runs all checks and twelve control runs with damaged data or a target that is too high, all of which must fail.

\subsection{Questions}\label{sec:questions}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Is $\kappa_v(K_{3,3})=\kappa_v(K_5)=1$ for $d=3$? By Remark~\ref{rem:kappa} this would give the value $1-\frac1m$ for $d=3$ and all arrangements of blocks of type $K_{3,3}$ and $K_5$. The first open case is that of three nonplanar blocks to which Theorem~\ref{thm:mixed} does not apply.
\item Is $Q_{K_{3,3}}(s)=1$ or $Q_{K_5}(s)=1$ for $d=5$ and $s\ne0$? These numbers lie in $[\frac56,1]$ and $[\frac45,1]$ (Corollary~\ref{cor:alld}). By Proposition~\ref{prop:exist} they decide whether nonplanar graphs with the value $1-\frac1m$ exist for $d=5$.
\item What is $Q_{K_6}(s)$ for $d=3$ and $s\ne0$? We know $\frac12\le Q_{K_6}(s)\le1$. If the value is $1$, then $\nutr(H,b)=1-\frac1m$ for all connected graphs with at most six vertices (Remark~\ref{rem:limits}).
\item What is $Q_{V_8}(s)$ for $d=3$ and $s\ne0$? We have $n_d(V_8)=1$ for odd $d$, but we know no better lower bound than $\frac12$.
\item Is there a graph with $0<Q_H(s)<1$ for some $d$ and $s$? In all cases in which we know the value it is $0$ or $1$. By Corollary~\ref{cor:planar2sum}, a planar 2-sum that changes $Q$ would give such a graph.
\item Does \eqref{eq:polygon} hold for $K_5$ and $d=3$? In other words, can the constant $3$ of Theorem~\ref{thm:onecrossing} be replaced by $1$ for $K_5$? By Theorem~\ref{thm:reduction} this would give the value $1-\frac1m$ for all connected graphs with $m\ge2$ vertices and without a $K_{3,3}$ minor.
\item Which graphs are the minor-minimal graphs that are not strongly rigid for a given odd $d$? By the theorem of Robertson and Seymour~\cite{RobertsonSeymour2004} there are finitely many. The graph $V_8$ is one of them, and for $d\in\{3,5\}$ it is the only one with at most twelve edges.
\item Is every connected graph that embeds in the projective plane rigid at every vertex for odd $d$? This holds for the graphs of Corollaries~\ref{cor:class} and~\ref{cor:K6} and for the Petersen graph.
\item What is the smallest $n$ with $n_p(K_{3,n})=p$ for a prime $p\ge5$? It is $3$ for $p=2$ and $5$ for $p=3$, and it is at most $2p-1$ by Theorem~\ref{thm:poly}; for $p=5$ it is $6$, $7$, $8$ or $9$. What is $n_d(K_{3,5})$ for even $d$?
\item Which graphs that do not embed in the projective plane have $n_3=1$? In particular, is $K_{4,4}$ without an edge rigid at every vertex for $d=3$?
\end{enumerate}

\section*{Data and code}
The following statements rest on a computation; all others follow from them or are proved by hand.
\begin{itemize}
\item Propositions~\ref{prop:K33}, \ref{prop:K5} and~\ref{prop:half}: the four certificates of Table~\ref{tab:cert}, each checked by two independent programs (Section~\ref{sec:verify}). The second programs need about half an hour, without the control runs.
\item Theorem~\ref{thm:arc}: the files of Section~\ref{sec:arcdata}. The check takes about three minutes.
\item Proposition~\ref{prop:K1222}: eighteen matrices over $\mathbb F_3$ and four plane graphs given as rotation systems, each checked by two short programs in a few seconds.
\item Proposition~\ref{prop:twelve}: the lists of graphs and the programs for the coset enumerations.
\end{itemize}
The archive also contains programs that check the solution of Theorem~\ref{thm:poly} for $K_{3,3}$, $K_{3,5}$ and $K_{3,9}$ from the definition, and two further solutions for $K_{3,5}$ and $d=3$; the proofs do not use them.
All files, the control runs, the logs and the SHA-256 sums are archived at \DataDOI.
\enlargethispage{2\baselineskip}

\bibliographystyle{unsrturl}
\bibliography{refs}

\begin{thebibliography}{10}

\bibitem{SlofstraZhang2024}
William Slofstra and Lu-Ming Zhang.
\newblock Operator solutions of linear systems and small cancellation, 2024.
\newblock Version 2, 2026.
\newblock \href {https://arxiv.org/abs/2412.10305} {\path{arXiv:2412.10305}}.

\bibitem{Mermin90}
N.~David Mermin.
\newblock Simple unified form for the major no-hidden-variables theorems.
\newblock {\em Phys. Rev. Lett.}, 65(27):3373--3376, 1990.
\newblock \href {https://doi.org/10.1103/PhysRevLett.65.3373}
  {\path{doi:10.1103/PhysRevLett.65.3373}}.

\bibitem{Peres90}
Asher Peres.
\newblock Incompatible results of quantum measurements.
\newblock {\em Phys. Lett. A}, 151(3--4):107--108, 1990.
\newblock \href {https://doi.org/10.1016/0375-9601(90)90172-K}
  {\path{doi:10.1016/0375-9601(90)90172-K}}.

\bibitem{Mermin93}
N.~David Mermin.
\newblock Hidden variables and the two theorems of {J}ohn {B}ell.
\newblock {\em Rev. Mod. Phys.}, 65(3):803--815, 1993.
\newblock \href {https://doi.org/10.1103/RevModPhys.65.803}
  {\path{doi:10.1103/RevModPhys.65.803}}.

\bibitem{Arkhipov2012}
Alex Arkhipov.
\newblock Extending and characterizing quantum magic games, 2012.
\newblock \href {https://arxiv.org/abs/1209.3819} {\path{arXiv:1209.3819}}.

\bibitem{CleveLiuSlofstra2017}
Richard Cleve, Li~Liu, and William Slofstra.
\newblock Perfect commuting-operator strategies for linear system games.
\newblock {\em Journal of Mathematical Physics}, 58(1):012202, 2017.
\newblock \href {https://arxiv.org/abs/1606.02278} {\path{arXiv:1606.02278}},
  \href {https://doi.org/10.1063/1.4973422} {\path{doi:10.1063/1.4973422}}.

\bibitem{CleveMittal2014}
Richard Cleve and Rajat Mittal.
\newblock Characterization of binary constraint system games.
\newblock In {\em Automata, Languages, and Programming (ICALP 2014)}, Lecture
  Notes in Computer Science, pages 320--331. Springer, 2014.
\newblock \href {https://doi.org/10.1007/978-3-662-43948-7_27}
  {\path{doi:10.1007/978-3-662-43948-7_27}}.

\bibitem{PRSS2023}
Connor Paddock, Vincent Russo, Turner Silverthorne, and William Slofstra.
\newblock {A}rkhipov's theorem, graph minors, and linear system nonlocal games.
\newblock {\em Algebr. Comb.}, 6(4):1119--1162, 2023.
\newblock \href {https://arxiv.org/abs/2205.04645} {\path{arXiv:2205.04645}},
  \href {https://doi.org/10.5802/alco.292} {\path{doi:10.5802/alco.292}}.

\bibitem{Hossain2026}
Tahmeed Hossain.
\newblock Outerplanarity decides all-versus-nothing proofs of contextuality,
  2026.
\newblock \href {https://arxiv.org/abs/2612.00315} {\path{arXiv:2612.00315}}.

\bibitem{CMMN2020}
David Cui, Arthur Mehta, Hamoon Mousavi, and Seyed~Sajjad Nezhadi.
\newblock A generalization of {CHSH} and the algebraic structure of optimal
  strategies.
\newblock {\em Quantum}, 4:346, 2020.
\newblock \href {https://arxiv.org/abs/1911.01593} {\path{arXiv:1911.01593}},
  \href {https://doi.org/10.22331/q-2020-10-21-346}
  {\path{doi:10.22331/q-2020-10-21-346}}.

\bibitem{MNP2021}
Laura Man{\v{c}}inska, Thor~Gabelgaard Nielsen, and Jitendra Prakash.
\newblock Glued magic games self-test maximally entangled states, 2021.
\newblock Version 2.
\newblock \href {https://arxiv.org/abs/2105.10658} {\path{arXiv:2105.10658}}.

\bibitem{ParityValues}
Igor Postanovsky.
\newblock Tracial values of parity systems: planarity, six equations and
  undecidability.
\newblock Version 1,
  {\href{https://doi.org/10.5281/zenodo.25576616}{doi:\allowbreak
  10.5281/\allowbreak zenodo.25576616}}, 2026.

\bibitem{ColadangeloStark2017}
Andrea Coladangelo and Jalex Stark.
\newblock Robust self-testing for linear constraint system games, 2017.
\newblock Version 2.
\newblock \href {https://arxiv.org/abs/1709.09267} {\path{arXiv:1709.09267}}.

\bibitem{QassimWallman2020}
Hammam Qassim and Joel~J. Wallman.
\newblock Classical vs quantum satisfiability in linear constraint systems
  modulo an integer.
\newblock {\em J. Phys. A}, 53(38):385304, 2020.
\newblock \href {https://arxiv.org/abs/1911.11171} {\path{arXiv:1911.11171}},
  \href {https://doi.org/10.1088/1751-8121/aba306}
  {\path{doi:10.1088/1751-8121/aba306}}.

\bibitem{DDZ2026}
Josse {van Dobben de Bruyn}, Remy {van Dobben de Bruyn}, and Peter Zeman.
\newblock {M}ermin--{P}eres magic rectangles modulo odd primes, 2026.
\newblock Version 2.
\newblock \href {https://arxiv.org/abs/2609.20746} {\path{arXiv:2609.20746}}.

\bibitem{Negami1986}
Seiya Negami.
\newblock Enumeration of projective-planar embeddings of graphs.
\newblock {\em Discrete Math.}, 62(3):299--306, 1986.
\newblock \href {https://doi.org/10.1016/0012-365X(86)90217-7}
  {\path{doi:10.1016/0012-365X(86)90217-7}}.

\bibitem{ArchdeaconRichter1990}
Dan Archdeacon and R.~Bruce Richter.
\newblock On the parity of planar covers.
\newblock {\em J. Graph Theory}, 14(2):199--204, 1990.
\newblock \href {https://doi.org/10.1002/jgt.3190140208}
  {\path{doi:10.1002/jgt.3190140208}}.

\bibitem{ANP2025}
Dickson Y.~B. Annor, Yuri Nikolayevsky, and Michael~S. Payne.
\newblock {$K_{1,2,2,2}$} has no {$n$}-fold planar cover for {$n<14$}.
\newblock {\em Graphs Combin.}, 41(6), 2025.
\newblock Article 126.
\newblock \href {https://doi.org/10.1007/s00373-025-02983-w}
  {\path{doi:10.1007/s00373-025-02983-w}}.

\bibitem{DdBGEMS2025}
Josse {van Dobben de Bruyn}.
\newblock Harmonic homomorphisms, leaking non-abelian flows, and {N}egami's
  conjecture.
\newblock Abstract of a talk at GEMS 2025, 2025.
\newblock Joint work with D. E. Roberson.
\newblock URL: \url{https://www.savbb.sk/conf/gems25/abstracts.html}.

\bibitem{Correia2026}
Tom{\'a}s Correia.
\newblock Every finite planar cover of {$K_{1,2,2,2}$} has fold at least 30,
  2026.
\newblock Version 7.2.
\newblock \href {https://doi.org/10.5281/zenodo.24877091}
  {\path{doi:10.5281/zenodo.24877091}}.

\bibitem{Gajjala2026}
Rishikesh Gajjala.
\newblock A proof of {N}egami's planar cover conjecture.
\newblock Preprint, Hexagon 2612.02272, version 2, 2026.
\newblock URL: \url{https://hexagonmath.org/abs/2612.02272}.

\bibitem{Wagner1937}
K.~Wagner.
\newblock {\"U}ber eine {E}rweiterung eines {S}atzes von {K}uratowski.
\newblock {\em Deutsche Math.}, 2:280--285, 1937.

\bibitem{Hall1943}
Dick~Wick Hall.
\newblock A note on primitive skew curves.
\newblock {\em Bull. Amer. Math. Soc.}, 49(12):935--936, 1943.
\newblock \href {https://doi.org/10.1090/S0002-9904-1943-08065-2}
  {\path{doi:10.1090/S0002-9904-1943-08065-2}}.

\bibitem{Thomas1999}
Robin Thomas.
\newblock Recent excluded minor theorems for graphs.
\newblock In {\em Surveys in Combinatorics, 1999}, volume 267 of {\em London
  Math. Soc. Lecture Note Ser.}, pages 201--222. Cambridge University Press,
  1999.
\newblock \href {https://doi.org/10.1017/CBO9780511721335.008}
  {\path{doi:10.1017/CBO9780511721335.008}}.

\bibitem{Tutte1966}
W.~T. Tutte.
\newblock {\em Connectivity in graphs}.
\newblock University of Toronto Press, 1966.
\newblock \href {https://doi.org/10.3138/9781487584863}
  {\path{doi:10.3138/9781487584863}}.

\bibitem{Hlineny2010}
Petr Hlin{\v{e}}n{\'y}.
\newblock 20 years of {N}egami's planar cover conjecture.
\newblock {\em Graphs Combin.}, 26(4):525--536, 2010.
\newblock \href {https://doi.org/10.1007/s00373-010-0934-9}
  {\path{doi:10.1007/s00373-010-0934-9}}.

\bibitem{Voiculescu1985}
Dan Voiculescu.
\newblock Symmetries of some reduced free product {$C^*$}-algebras.
\newblock In {\em Operator Algebras and their Connections with Topology and
  Ergodic Theory}, volume 1132 of {\em Lecture Notes in Mathematics}, pages
  556--588. Springer, 1985.
\newblock \href {https://doi.org/10.1007/BFb0074909}
  {\path{doi:10.1007/BFb0074909}}.

\bibitem{Popa1993}
Sorin Popa.
\newblock {M}arkov traces on universal {J}ones algebras and subfactors of
  finite index.
\newblock {\em Invent. Math.}, 111(1):375--405, 1993.
\newblock \href {https://doi.org/10.1007/BF01231293}
  {\path{doi:10.1007/BF01231293}}.

\bibitem{Archdeacon1981}
Dan Archdeacon.
\newblock A {K}uratowski theorem for the projective plane.
\newblock {\em J. Graph Theory}, 5(3):243--246, 1981.
\newblock \href {https://doi.org/10.1002/jgt.3190050305}
  {\path{doi:10.1002/jgt.3190050305}}.

\bibitem{GHW1979}
Henry~H. Glover, John~P. Huneke, and Chin~San Wang.
\newblock 103 graphs that are irreducible for the projective plane.
\newblock {\em J. Combin. Theory Ser. B}, 27(3):332--370, 1979.
\newblock \href {https://doi.org/10.1016/0095-8956(79)90022-4}
  {\path{doi:10.1016/0095-8956(79)90022-4}}.

\bibitem{Lazard1954}
Michel Lazard.
\newblock Sur les groupes nilpotents et les anneaux de {L}ie.
\newblock {\em Ann. Sci. \'Ecole Norm. Sup. (3)}, 71:101--190, 1954.

\bibitem{Khukhro1998}
E.~I. Khukhro.
\newblock {\em $p$-Automorphisms of Finite $p$-Groups}, volume 246 of {\em
  London Math. Soc. Lecture Note Ser.}
\newblock Cambridge University Press, 1998.

\bibitem{RobertsonSeymour2004}
Neil Robertson and Paul~D. Seymour.
\newblock Graph minors. {XX}. {Wagner}'s conjecture.
\newblock {\em J. Combin. Theory Ser. B}, 92(2):325--357, 2004.
\newblock \href {https://doi.org/10.1016/j.jctb.2004.08.001}
  {\path{doi:10.1016/j.jctb.2004.08.001}}.

\end{thebibliography}
\end{document}